\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=164mm,textheight=248mm,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amssymb,booktabs,fancyvrb,tikz}
\usepackage[unicode,colorlinks=true,linkcolor=teal!65!black,citecolor=teal!65!black,urlcolor=teal!65!black]{hyperref}
\hypersetup{pdfauthor={Chunqing Liu and Chuyu Liu}}
\hypersetup{pdftitle={Four Integers Suffice for an Infinite Additive-Square-Free Word}}
\hypersetup{pdfkeywords={Additive square, combinatorics on words, pattern avoidance, Brown-Freedman conjecture}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\cA}{\mathcal A}

\newcommand{\cR}{\mathcal R}
\newcommand{\one}{\mathbf 1}
\newcommand{\parv}{\mathop{\rm Par}}
\newcommand{\tot}{\mathop{\rm tot}}

\newcommand{\D}{\Delta}
\newcommand{\cW}{\mathcal W}

\newcommand{\tabfont}{\fontsize{9.15}{10.15}\selectfont}
\makeatletter
\newenvironment{inplace}[1]{%
  \par\medskip\noindent\begin{minipage}{\linewidth}%
  \def\@captype{#1}\abovecaptionskip=5pt\belowcaptionskip=5pt
  \centering\small}{\end{minipage}\par\medskip}
\makeatother

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\begin{document}
\title[Four integers suffice]{Four Integers Suffice for an Infinite\\ Additive-Square-Free Word}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{}
\begin{abstract}
We construct an infinite word over four positive integers in which adjacent nonempty blocks of equal length always have different sums. Four is best possible. The difficulty in passing from letter counts to a single sum is that distinct count vectors may have the same weight. We keep the positions of two letters periodic while the count of a third records an auxiliary word. After two local corrections, the two bounded count discrepancies cut the lattice of possible coincidences down to the origin and eight other points. We exclude these points by comparing inverse images of three cuts with the local data possible at those cuts.
\end{abstract}
\maketitle

\section{The result and the obstruction}
Index words from zero. An \emph{additive square} consists of two adjacent blocks of the same positive length and the same sum. The two blocks need not be permutations of each other. For example, $(1,4)(2,3)$ is an additive square, although the two halves share no letter.
\begin{thm}\label{main}
The single explicit word $u$ defined in Section~\ref{construction} has
\[
  u(\N)=\{1,341747,241702884,241774791\},\qquad \N=\{0,1,\ldots\},
\]
and, for every $i\ge0$ and every $h\ge1$,
\begin{equation}\label{sums}
 \sum_{j=0}^{h-1}u(i+j)\ne\sum_{j=0}^{h-1}u(i+h+j).
\end{equation}
Every eight consecutive terms contain all four letters. The minimum cardinality of an integer alphabet supporting such an infinite word is four.
\end{thm}
The diameter $241774790$ is an upper bound for the least possible diameter. Appendix~\ref{affine} deals only with affine changes of these particular labels.

\subsection{Why three fail}
An \emph{Abelian square} has the same number of each letter in both halves, so it is an additive square under every numerical labeling. We recall the classical length-eight obstruction \cite[\S1, p.~41]{Ke}. Name letters $0,1,2$ in order of first appearance. From a surviving prefix with $b$ different letters append each of $0,\ldots,\min(b,2)$. For a resulting word $v$ of length $n$, discard it if for some $1\le j\le n/2$ the sorted lists of $v[n-2j,n-j)$ and $v[n-j,n)$ agree. Any new square must end at the appended letter, so induction makes this test exhaustive.
\begin{inplace}{table}
\caption{Ternary prefixes up to renaming}
\label{ternary}
\begin{tabular}{@{}lrrrrrrrrr@{}}\toprule
Length &0&1&2&3&4&5&6&7&8\\
Tested &1&1&2&3&6&9&15&15&9\\
Surviving &1&1&1&2&3&5&5&3&0\\
\bottomrule\end{tabular}
\end{inplace}
In Table~\ref{ternary} the three survivors at length seven are $0102010$, $0102101$ and $0121012$. Hence every length-eight factor of an avoiding word on at most four letters uses all four.

\subsection{The question in the literature}
Brown and Freedman \cite[conjecture after Theorem~9, pp.~595--596]{BF} give both formulations, one for bounded sequences of positive integers and one for strictly increasing integer sequences with bounded gaps. Put $s_n=1+\sum_{k<n}u(k)$. Then $(s_n)$ is strictly increasing with bounded gaps, and equality in \eqref{sums} says exactly that $s_i,s_{i+h},s_{i+2h}$ are in arithmetic progression. Conversely, the successive gaps recover a bounded positive word. This is the same problem in prefix coordinates. A finite integer alphabet can always be translated to positive integers.

Ker\"anen's four-letter construction \cite[\S3, Theorem~1, p.~44]{Ke} avoids Abelian squares. Numerical labels can introduce new coincidences. For a real four-element set $S$, let $g(S)$ be the supremum of lengths of additive-square-free words on $S$ \cite[Definition~3, p.~2]{FB}. If $S=\{a,b,c,d\}$ with $a<b<c<d$ and $a+d=b+c$, Freedman and Brown \cite[Theorem~1 and Table~1, p.~4]{FB} give $g(S)\le60$. Zhang \cite[Theorem~1, p.~2]{Zh} classifies the sets with $g(S)<139$. For four integers, if the diameter divided by the gcd of the differences is at most seven, then $g(S)\le167$ \cite[p.~3, after Proposition~2]{Zh}.

Two versions of the same arXiv entry give successive bounds. In v1 Shallit specifies six positive integers in \cite[\S2, (1), p.~2]{Sh} and proves avoidance in \cite[\S6, pp.~6--7]{Sh}. In v2 Gabri\'c and Shallit \cite[Theorem~1 and the next paragraph, p.~2]{GS} use five integers, adding one for positivity. They close \cite[\S8, p.~12]{GS} with the question of whether four suffice. Theorem~\ref{main} gives an affirmative answer.

\subsection{How to dispense with a marker}
For a word $X$ let $P_X(t)$ be the column of counts in the half-open prefix $X[0,t)$, in symbol order $0,1,2,3$ for a four-letter word. Write $\tot v=\sum_jv_j$. For cuts $(t_0,t_1,t_2)$ put $\D F=F(t_0)-2F(t_1)+F(t_2)$. At equal spacing, $\D P_X$ counts the right block minus the left. Its coordinates sum to zero. One scalar equality still leaves a rank-two lattice of possible differences.

Our raw word has two periodic indicator sequences. Each full period contributes equally to the two blocks, so their discrepancies stay bounded at every scale. A third count varies to prevent matching whole rows. Two corrections remove short repetitions while preserving bounds on two linear forms. These forms are independent on the lattice of equal sums. Their bounds leave so few points that we can work back from each point separately (Figure~\ref{scheme}).
\begin{inplace}{figure}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},box/.style={draw=teal!70!black,rounded corners=2pt,align=center,minimum height=0.85cm,inner sep=4pt},arr/.style={->,>=stealth,thick,teal!70!black}]
\node[box] (a) at (0,0) {Equal sums};
\node[box] (b) at (3.25,0) {Eight nonzero\\differences};
\node[box] (c) at (6.9,0) {Invert $K$, then $J$\\633 keys with roles};
\node[box] (d) at (11,0) {No shared\\role triple};
\node[box] (e) at (0,-1.48) {Zero excluded\\by Abelian avoidance};
\node[box] (f) at (6.9,-1.48) {Forward scan of the raw word};
\draw[arr](a)--(b);\draw[arr](b)--(c);\draw[arr](c)--(d);\draw[arr](a)--(e);\draw[arr](f)-|(d);
\end{tikzpicture}
\par
\caption{From a putative equality to incompatible roles at three cuts}
\label{scheme}
\end{inplace}
Gabri\'c and Shallit \cite[Lemma~5, p.~10]{GS} start from zero count difference in the unmarked four-letter word to locate cells modulo a period and cuts relative to marker windows. Their equation \cite[Appendix~A, (8), p.~14]{GS} expresses the child difference in terms of the parent. Immediately afterwards they invert the incidence matrix and use the adjugate to test integrality. They also report a forward check on p.~15. Here we start from eight \emph{nonzero} differences and invert two repaired layers. We must retain the side of a double at each cut. We give the ranges and tests in full and use no external avoidance theorem or program.

\section{One computable word}\label{construction}
All offsets and table indices start at zero. Appendix~\ref{tables} gives the data, including the complete rules for reading the tables. The construction has three parts. A small substitution chooses bits, a row converts bits to symbols, and two corrections convert the raw word $X$ into $Y$ and then $Z$. Finally set
\begin{equation}\label{labels}
 u(i)=\lambda_{Z(i)},\qquad
 (\lambda_0,\lambda_1,\lambda_2,\lambda_3)=(341747,1,241774791,241702884).
\end{equation}

\subsection{An auxiliary word}
On $\cA=\{0,1,2,5,8,11,14,15,16,17,20,23,26,29,30\}$ define
\[
 H_x(r)=G_r+15\min(T_r,3x),\qquad
 \sigma(x)_r=H_x(r+1)-H_x(r)\quad(0\le r<68).
\]
The two arrays have 69 entries. Substituting the 15 values of $x$ gives only letters in $\cA$, with $\sigma(30)_0=30$. Hence $a=\lim_m\sigma^m(30)$ exists. To read $a_n$, start at 30 and apply $x\mapsto\sigma(x)_r$ for the base-68 digits $r$ of $n$, most significant first. With $P(n)=\sum_{j<n}a_j$, $H_x(68)=150+45x$ gives
\begin{equation}\label{source}
 P(68n+r)=150n+45P(n)+H_{a_n}(r).
\end{equation}

\subsection{Where the bits go}
Start with the 44-letter seed in Appendix~\ref{tables}. Apply the morphism $h_6$ of Rao and Rosenfeld \cite[preprint, \S5.1, p.~14]{RR} three times, using, in the order $a,b,c,d,e,f$,
\[
 ace,\quad adf,\quad bdf,\quad bdc,\quad afe,\quad bce.
\]
Replace each of the $M=1188$ resulting letters by its printed 129-symbol string. This gives a template of length $N=129M=153252$. We use the actual finite seed throughout. No fixed-point assertion about $h_6$ enters the argument.

Each row starts afresh from this template. In increasing order, overwrite its 394 disjoint slots by the low or high string of the indicated type. A zero bit means low. For instance the first slot starts at $387+46=433$, has length 212, and its two fillings contain 50 and 61 copies of symbol 2. For all 14 types the two fillings leave the template positions of symbols 1 and 3 unchanged, and high contains eleven more 2s and eleven fewer 0s than low. Thus switching a completed slot is invisible to counts of 1 and 3 and also to the count of 2 modulo 11. Inside the slot this last residue still matters.

\subsection{Which bits to use}
Split the 394 bits of row $n$ into stages $t=0,\ldots,30$ of lengths $k_t$ from the appendix. Let $\beta_t(x)$ be $0,1,3$ according as $x<t,x=t,x>t$. Stage 0 consists of four copies of $[a_n>0]$, and stage 30 of three copies of $[a_n=30]$. Here brackets denote indicators.

For an interior stage write $n=68m+r$. A direct entry, indexed by $(t,\beta_t(a_n),r,m\bmod 2)$, consists of a pair of bit strings $(D_t,E_t)$ of lengths $k_t$ and 18. Normally take $D_t$. The only recursive case is
\begin{equation}\label{rec}
 t=15,\qquad r=2j,\quad 1\le j\le29.
\end{equation}
In this case consult stage $j$ at row $m$ and use its second string $E_j$ for the whole stage 15. If $j=15$ repeat the rule, returning the resulting string as both strings of that stage. Direct entries at 15 also have $E_{15}=D_{15}$. The recursion decreases $n$. It preserves the category because $\sigma(x)_{2j}$ is $0,15,30$ as $x$ lies below, at, or above $j$. In particular a string of trailing digits 30 can be stripped.

Write $b_v(n)$ for bit $v$, $z_v(n)=\sum_{w<v} b_w(n)$, and concatenate the completed rows from $n=0$ onwards to form $X$. The second strings are needed only at a particular degeneracy of \eqref{source}, explained in Appendix~\ref{pathproof}.

\subsection{Two repairs}
The raw word may contain $xx$. Replacing both letters by identical images would create a long square. Instead, encode an entire maximal constant run as one tile. In the inputs used below runs have length one or two, as proved in Sections~\ref{raw} and \ref{repair}. A singleton $x$ has type $(x,0)$. A double $xx$ followed by $x+d$ has type $(x,d)$, with $d\ne0$. Arithmetic on symbols is modulo four. Let $w=1+[d\ne0]$ be the width.

Let $R$ be $J$ or $K$, of length $L=27$ or $114$. With $R_d$ the printed patch of length $2m$, form
\[
 T_R(x,0)=x+R,\qquad
 T_R(x,d)=x+\big(R[0,L-m)\ R_d\ R[m,L)\big)\quad(d\ne0).
\]
Addition here shifts every symbol. For $J$ the three half-widths are $26,9,7$. For $K$ only $d=3$ occurs and $m=26$. The unpatched $K$ is entry 144 (counting from one) of Ker\"anen's list \cite{Ktab} under $a,b,c,d=0,1,2,3$. Concatenate the tiles, then drop exactly $2L$ output symbols, even if this cuts a tile in half. Apply this operation first with $J$ to get $Y$, then with $K$ to get $Z$.

\subsection{Reading a position}
To read output position $t$ in one layer put $p=2+\lfloor t/L\rfloor$. If the input letter at $p$ equals its predecessor put $o=p-1$, otherwise $o=p$. Read the run at $o$ and return entry $t+2L-Lo$ of its tile. Two such calls reduce to a bounded number of raw positions. For each divide by $N$, find its slot, and compute just that bit, or read the unchanged template. In particular $X$ starts $313300201300$, $Y$ starts $311003020030$. Position zero of $Z$ uses the second half of the $11$ tile in $Y$ and gives symbol 2. Here are 16 symbols of $Z$ starting at each indicated position, before \eqref{labels}.
\[
\begin{array}{r@{\quad}l@{\qquad}r@{\quad}l}
0&\mathtt{2032313032030103}&113&\mathtt{1012023212320323}\\
3077&\mathtt{0203231303203010}&471703264&\mathtt{2131030230131210}\\
10^{20}&\mathtt{3123130313212023}&10^{30}&\mathtt{2312101213103231}
\end{array}
\]

\section{What the raw word prevents}\label{raw}
Let $B,C,D$ count symbols $1,3,2$, respectively, in prefixes of $X$. We need two facts at every scale.
\begin{prop}\label{rawprop}
The word $X$ contains no triple $xxx$ and no Abelian square of half-length $h\ge2$. On every equidistant triple,
\begin{equation}\label{bounds}
 -429\le\D B\le421,\qquad -338\le\D C\le327.
\end{equation}
\end{prop}
We prove this using a path property. It is useful to see why we need a path, rather than just its endpoint. At a row boundary the surplus of 2's is eleven times the total number of high slots. A cut inside a row sees only some of those slots. We therefore control the discrepancies after \emph{each} slot.
\begin{lem}\label{walk}
We have $z_{394}(n)=97+7a_n$. At any three rows $n,n+q,n+2q$ with $q>0$ put $F_v=7\D P+\D z_v$. Then
\[
 F_v\ne0\quad(0\le v\le394),\qquad F_vF_{v+1}>0\quad(v\in\cW).
\]
The set $\cW$ of 70 edges is printed as $W$ in Appendix~\ref{tables}.
\end{lem}
The proof in Appendix~\ref{pathproof} uses only \eqref{source} and the bit tables. Thus the following argument does not assume any avoidance property of the repaired word.

\subsection{A small grid for a large period}\label{grid}
Directly count the all-low row. Its $(B,C,D)$ totals are $(30051,41013,38699)$. Thus in row $n$ the last count is $38699+11(97+7a_n)=39766+77a_n$. The two fixed counts are independent of the bits. To verify \eqref{bounds} and locate their common zeros, the following grid also serves later for nonzero targets.

Write each cut as a row number times $N$ plus a row offset. For a prescribed position difference $\delta=\D t\in\{-1,0,1\}$ write the first two offsets as $129I+i,129J'+j$, with $0\le I,J'<M$ and $0\le i,j<129$. Euclidean division, including for negative dividends, gives
\begin{align}
 2j-i+\delta &=129s+k,\quad 0\le k<129,\label{grid1}\\
 2J'-I+s&=M\rho+H,\quad 0\le H<M.\label{grid2}
\end{align}
Thus the third offset is $129H+k$ and the row-number difference is $\rho$. Both carries belong to $\{-1,0,1\}$. Every choice of the first two offsets is covered. No condition on the size of the absolute row numbers remains.

Let $U_I$ count $(1,3)$ up to the start of tile $I$ in the template, let $A_I$ be its type in $h_6^3(\mathrm{seed})$, and let $V_A(i)$ count these symbols within the first $i$ positions of type $A$. Then $(\D B,\D C)$ is
\begin{equation}\label{split}
 \underbrace{U_I-2U_{J'}+U_H+\rho U_M}_{\mathcal B}
 +\underbrace{V_{A_I}(i)-2V_{A_{J'}}(j)+V_{A_H}(k)}_{\mathcal L}.
\end{equation}
For clarity, here is the entire calculation for $\delta=0$. For each $s$ and ordered triple of types, collect all pairs $(\mathcal L,j-i)$ from \eqref{grid1}. For each $I,J'$ compute \eqref{grid2} and use the corresponding list. Add the minimum and maximum of each local coordinate to the same coordinate of $\mathcal B$. If a local pair has $\mathcal L=-\mathcal B$, record $129(J'-I)+j-i$ modulo $N$ in $[-N/2,N/2)$. Every member of that list is usable with this boundary pair because the type triple and carry agree. Taking extrema gives \eqref{bounds}. The set of recorded differences has 279 elements, with extremes $-173,173$. In particular,
\begin{equation}\label{near}
 \D B=\D C=0\ \Longrightarrow\ h=qN+s',\qquad q\ge0,\quad |s'|\le173.
\end{equation}

\subsection{The third count, including row boundaries}
Write $B_0,C_0,D_0$ for all-low prefix counts and $D_1$ for the all-high count of 2. Extend low counts to $[-346,N+345]$ by adding the corresponding total for a shift by $N$. For a cut $p$ in this interval choose the slot $v(p)$ by splitting each gap at the floor of the midpoint between the previous exclusive end and the next start. The midpoint goes to the right slot. Use slot 0 before all the slots and 393 after them. Put
\[
 g(p)=(D_1-D_0)(\max(0,\min(p,N)))-11v(p).
\]
This is the change contributed by the current slot up to the cut. Both row ends have at least 346 unmodified symbols. Previous high slots contribute 11 each, whence for $nN+p\ge0$,
\begin{equation}\label{extended}
 D(nN+p)=39766n+77P(n)+D_0(p)+11z_{v(p)}(n)+g(p)b_{v(p)}(n).
\end{equation}
For $p<0$ the last two terms vanish. For $p\ge N$ they sum to $11z_{394}(n)$, precisely the correction needed for the next row. This explains why the same formula crosses a seam.

Under \eqref{near}, align the three cuts with rows $n,n+q,n+2q$. The offsets are $a,a+s',a+2s'$ with $0\le a<N$. Reverse the endpoints for the local calculation if $s'<0$. This gives a nondecreasing triple $x,y,z=x+2l$ with $y=x+l$, $0\le l\le173$, $-346\le x<N$. The second difference is unchanged. In the following finite test use all these $x,l$, retaining just the triples with $\D B_0=\D C_0=0$.

Use the middle slot $v=v(y)$ as reference. For $p=x,z$ put $d_p=v(p)-v$. Test $|d_p|\le1$. If $b$ is the bit at $v$ and $e$ is an independently allowed bit for a neighboring slot in that row, the correction relative to $11z_v$ is
\[
 R_p(b,e)=
 \begin{cases}
 (g(p)-11)e&d_p=-1,\\
 g(p)b&d_p=0,\\
 11b+g(p)e&d_p=1.
 \end{cases}
\]
For example, in the previous slot the reference already includes its full contribution, so we subtract $11e$. For each of the $2^5$ assignments $i,j,k,r,s\in\{0,1\}$ put
\[
 m=\D D_0+R_x(i,r)-2g(y)j+R_z(k,s),\qquad \epsilon=i-2j+k.
\]
The tests are the following two implications.
\begin{align*}
 l\ge2,\quad i=j=k&\ \Longrightarrow\ m\ne0,\\
 11\mid m,\quad m\notin\{0,11\epsilon\}
 &\ \Longrightarrow\ v\in\cW,\quad(-m)(11\epsilon-m)<0 .
\end{align*}
The loop leaves 411445 offset triples and 2021 distinct inputs
\[
 (d_x,d_z,g(x),g(y),g(z),\D D_0,[v\in\cW],[l\ge2]).
\]
Both implications hold for each input. This enumeration uses only the two printed fillings, with no estimate on $q$.

For the actual bits, the terms linear in the row number cancel. Thus \eqref{extended} gives $\D D=11F_v+m$ and $F_{v+1}=F_v+\epsilon$. If $q=0$ and $h\ge2$, all three middle-slot bits agree, $l=h$ and $F_v=0$, so the first test suffices. If $q>0$ and $\D D=0$, then $11\mid m$. The two exceptional values of $m$ force $F_v=0$ or $F_{v+1}=0$. Otherwise the two signs differ on an edge of $\cW$. All three possibilities contradict Lemma~\ref{walk}.

Finally, the smallest gap between slots is 41. Every length-three window is therefore a window of the cyclic all-low or all-high row. Scanning both rows at the $N$ starts gives no $xxx$. This proves Proposition~\ref{rawprop}.

\section{Cuts in the two repairs}\label{repair}
For one layer let $A$ have column $x$ equal to the counts of $x+R$. Let $B^*$ be the integer matrix with $B^* A=D^*I_4$ specified below. Each successive column of $A$ and each successive row of $B^*$ is the previous one shifted cyclically one place to the right, reading a column from top to bottom.
\[
\begin{array}{c|c|r|r}
 R&A e_0 & e_0^{\mathsf T} B^*&D^*\\\hline
 J&(7,11,4,5)^{\mathsf T}&(-1,17,-10,-1)&135\\
 K&(22,34,31,27)^{\mathsf T}&(-7549,7157,659,773)&118560
\end{array}
\]
Count each corrected tile to check $\parv(T_R(x,d))=wAe_x$, where $e_x$ is the coordinate column. The two nominal halves of a double tile need not have equal counts.

\subsection{Cut identity and the carry}
A layer has input $U$ and output $V$. Write $t+2L=Lp+r$, $0\le r<L$. If the containing tile starts at input position $o$, write $a=t+2L-Lo$, $0\le a<wL$, and let $Q(a)$ count the first $a$ symbols of this tile. Assign a boundary cut to the tile on its right. Define
\begin{equation}\label{identity}
 E=Q(a)-\lfloor a/L\rfloor Ae_x,\qquad
 P_V(t)=A P_U(p)+E-C_R.
\end{equation}
Indeed, before truncation the prefix has counts $A P_U(o)+Q(a)$, and $p-o=\lfloor a/L\rfloor$ copies of $x$ precede the nominal cut in this run. The constant $C_R$ is the right side before subtraction at $t=0$. For three cuts we get
\begin{equation}\label{carry}
 t_j+2L=Lp_j+r_j,\qquad \D t=L\D p+\D r,\qquad
 \D P_V=A\D P_U+\D E.
\end{equation}
If $|\D t|\le1$ then $L|\D p|\le 1+2(L-1)<2L$. This gives $\D p\in\{-1,0,1\}$ and applies again at the next layer. For the case $\D t=0$ see also \cite[(7), p.~10]{GS}. For an illustration unrelated to the construction, $0\mapsto001$, $1\mapsto111$ maps $0101$ to $00111\,10011\,11$. Cuts $(0,5,10)$ give equal counts but their parents are $(0,1,3)$. Even an Abelian square does not justify imposing $\D p=0$.

\subsection{Eliminating the origin}
\begin{lem}\label{origin}
The word $Z$ is Abelian-square-free.
\end{lem}
\begin{proof}
Suppose the input has no $xxx$ and no Abelian square of half-length at least two. For $K$ require also that every double $xx$ is followed by $x-1$. All tiles begin and end with $x$, so no equal pair straddles a tile boundary. Scanning the adjacent pairs inside all $J$ tiles gives 180 equal pairs, each followed in its own tile by its letter minus one. The $K$ tiles have none. Thus only half-lengths $h\ge2$ need the following test.

We may move a parent cut to either end of its run or to its interior, compensating in its error. This freedom is useful because the middle of an Abelian square of half-length one must split a double. For instance, in a double tile the three choices of parent $o,o+1,o+2$ have errors $Q,Q-Ae_x,Q-2Ae_x$. They are three identities for the same prefix.

Make one record for every $(x,d,a)$ with allowed $d$ and $0\le a<wL$. Group by $B^*Q(a)\bmod D^*$ in all four coordinates. For each ordered pair of group keys $k_0,k_1$ visit all triples from groups $k_0,k_1,2k_1-k_0$ modulo $D^*$. This covers every zero difference by \eqref{identity} at the three run origins. For each triple search $0\le i_j\le w_j$ for a choice with
\[
 v_j=Q_j(a_j)-i_j A e_{x_j},\qquad v_0-2v_1+v_2=0.
\]
Require in addition that each $g=-1,0,1$ fails at least one of the following necessary tests.
\begin{enumerate}
\item $Lg+\tot(v_1-v_0)\ge2$.
\item If $g\ne0$, then $w_1=2$ and $i_1=1$.
\item For $j=0,1$ put $b=g+i_j-i_{j+1}$. If $b=0$, the two tile types must agree. Otherwise require $b\ge w_j$. In case of equality require distinct letters, the indicated successor of a left double to equal the right letter, and the indicated successor of a right double to differ from the left letter.
\end{enumerate}
To justify the test, for an actual zero difference $A$ is invertible and the rebased parents $o_j+i_j$ have zero count difference. Taking totals gives a signed common gap $g$. If $|g|\ge2$ they contradict the input hypothesis, in reverse order if necessary. If $|g|=1$ the middle parent splits a double. The first test gives the child gap, and $b$ is the distance between the two run origins. Its last restriction excludes $xyyx$, itself an Abelian square. For example, placing the $J$ tiles $(0,0)$ and $(1,3)$ next to each other would give equal counts $(4,6,11,4)$ at cuts $25,50,75$ in their concatenation. The specified successor would force $0110$ in the input. Thus one successful rebasing rules out an actual occurrence independently of its original offsets.
\begin{inplace}{table}
\caption{Rebasing the cuts for zero difference}
\label{rebasing}
\begin{tabular}{@{}crrrrr@{}}\toprule
Layer & Cuts & Keys & Key triples & Cut triples & No such rebasing\\
\midrule
$J$&756&207&2003&92184&0\\
$K$&1368&596&3150&32484&0\\\bottomrule
\end{tabular}
\end{inplace}
The loop above gives Table~\ref{rebasing}. Apply it first to $X$ by Proposition~\ref{rawprop} and then to $Y$. Cutting off an initial segment creates no new factor.
\end{proof}

\section{The lattice of possible collisions}\label{lattice}
How can we use the two periodic indicators after both corrections? The matrices are invertible. Pulling a raw count through their inverses and clearing denominators gives two useful integral rows. It pays to subtract their means before bounding the error.
\begin{lem}\label{obs}
For equidistant cuts in $Z$, put $z=((\D P_Z)_1,(\D P_Z)_2,(\D P_Z)_3)$. Then
\begin{align}
 |(59,-88,243)\cdot z|&\le6757920,\label{ineq1}\\
 |(331,88,147)\cdot z|&\le5338320.\label{ineq2}
\end{align}
\end{lem}
\begin{proof}
Prepend a zero to each row, calling the result $f$. Put $\bar f=4f-(\tot f)\one^{\mathsf T}$. Multiplication gives
\[
 \bar f A_K A_J=15600(4e_b^{\mathsf T}-\one^{\mathsf T}),\qquad b=1,3
\]
respectively. Apply \eqref{carry} twice, taking $E_J$ at the nominal $K$ parent and writing $p$ for the composite parent. Since $\tot\D P_Z=0$, we obtain
\[
 4 f\D P_Z=15600\D\big(4(P_X)_b(p)-p\big)+\bar f\D(A_K E_J+E_K).
\]
Over the same 756 and 1368 cuts as above, use the nominal errors in \eqref{identity} and take minima and maxima. For both rows the results are
\[
 -35360\le\bar f A_K E_J\le58240,\qquad
 -5980\le\bar f E_K\le8060.
\]
The composite parent is $p(t)=\lfloor(t+6384)/3078\rfloor$. Hence $|\D p|\le1$. Replace $p_2$ by $2p_1-p_0$, a nonnegative index since $p_1\ge p_0$. One step changes the centered count $4(P_X)_b(p)-p$ by $3$ or $-1$. The two errors together lie in $[-41340,66300]$, so their second difference is bounded by twice the width. Since the output cuts are equidistant, the total extra cost in $f\D P_Z$ is at most
\[
 \frac{3\cdot15600+2(66300+41340)}4=65520.
\]
Adding this to $15600$ times the respective bounds $429,338$ proves the claim, even when the rounded gap is zero.
\end{proof}
Suppose now that \eqref{sums} fails. Subtracting $\lambda_0$ from each label leaves $w\cdot z=0$. Set
\begin{align*}
 w&=(-341746,241433044,241361137),\\
 U&=(-749,-16986,16990),\qquad V=(14419,4753,-4734).
\end{align*}
The equality $U\times V=w$ identifies the real plane. For completeness over $\Z$ take $d=(-45586890,0,-64547)$. Then $w\cdot d=1$, so $[U\ V\ d]$ has determinant one. Its inverse is integral, and the coefficient of $d$ in $z$ is zero. Thus $z=mU+nV$ for unique integers $m,n$.

On this basis the two observations have matrix and determinant
\[
 \begin{pmatrix}5579147&-717905\\754843&4495055\end{pmatrix},
 \qquad D_0'=25620478182000 .
\]
Cramer's rule and \eqref{ineq1}--\eqref{ineq2} bound $D_0'|m|$ by $34209628705200$ and $D_0'|n|$ by $34884440619600$. Both are below $2D_0'$. Conversely, all nine pairs $m,n\in\{-1,0,1\}$ satisfy both bounds. Lemma~\ref{origin} rules out $(0,0)$. Restoring coordinate zero gives precisely eight candidates,
\begin{equation}\label{eight}
 \pm U',\quad \pm V',\quad \pm(U'+V'),\quad\pm(U'-V'),\qquad
 U'=(745,U),\quad V'=(-14438,V).
\end{equation}

\section{Coverage by the inverse catalogue}\label{inverse}
A cut needs two descriptions. Its prefix error determines the arithmetic of lifting it. The letter on its right and its place in a run determine which further lifts are possible. For example, the starts of the two nominal halves of an $xx$ tile have the same letter but can have different errors, and only the second has an equal left neighbor.

For a raw cut whose right-hand letter belongs to tile type $(x,d)$ of $J$, let $\ell=0$ for a singleton or the first member of a double and $\ell=1$ for the second. Encode the role by
\[
 \eta=x+4(d+3\ell)\in\{0,\ldots,27\}.
\]
For example, the second 3 in $331$ has $d=2$ and role 23. For a raw difference $p$ keep just
\begin{equation}\label{key}
 \kappa(p)=(\tot p,p_1,p_3,p_2\bmod11).
\end{equation}
In the row for this key set bit $\eta_0+28\eta_1+784\eta_2$ for each ordered role triple. Projection to \eqref{key} can only enlarge the set of admissible coincidences.

\subsection{Matching the two layers at a single cut}
Enumerate all nominal cuts of the two layers as in \eqref{identity}. For a $K$ cut $(x,d,a)$ its parent signature is the letter $x$ together with singleton, left or right, using $\lfloor a/114\rfloor$ to decide the side of a double. For a $J$ cut read its output letter at offset $a$ in the full tile. Determine its signature by testing its immediate neighbors for equality. A neighbor outside the tile is unequal by the run boundary rule. The relevant positions of $Y$ are at least two, so they have both neighbors even after truncation.

For each distinct $K$ error $e$ build the entire map
\[
\mathcal M_e(f)=\{\eta_J:\ E_K=e,\ E_J=f,\ \text{the cuts match}\}.
\]
Here a match means equal intermediate signatures and $\eta_J$ is the role of the $J$ input, with $\ell=\lfloor a/27\rfloor$. Take unions for repeated errors and store just the nonempty entries. Identify maps only when every $J$ error has the same set of roles. This leaves 607 errors $e$ and 25 maps. Number the distinct maps on first encounter as the four-coordinate $K$ errors are scanned in increasing lexicographic order.

\subsection{Lifting a target}
Given a target $z$ and three lists of errors, try every $e_0,e_1$ from the first two lists. Retrieve from the third list \emph{all} entries satisfying
\begin{equation}\label{lift}
 B^*e_2\equiv B^*(z-e_0+2e_1)\pmod{D^*},\qquad
 p=\frac{B^*(z-e_0+2e_1-e_2)}{D^*}.
\end{equation}
Use all four congruences. Since $B^*/D^*=A^{-1}$, these are exactly the integrality conditions. In particular no rounding is allowed.

For each target in \eqref{eight}, use \eqref{lift} at $K$ with all 607 errors per cut. Save $(p,\mathcal M_{e_0},\mathcal M_{e_1},\mathcal M_{e_2})$. Put the smaller endpoint index first, since the endpoints have equal coefficients. Keep the middle map fixed. For every resulting record apply \eqref{lift} to $J$ with target $p$, using the domains of the three maps. For the resulting raw vector $p'$ and chosen errors $f_j$, put the entire product
\[
 \mathcal M_{e_0}(f_0)\times\mathcal M_{e_1}(f_1)\times\mathcal M_{e_2}(f_2)
\]
and its endpoint reversal into row $\kappa(p')$ of the inverse catalogue $\cR$. Union the products as sets of triples. Taking three separate coordinate unions would destroy the relation between the cuts.

\begin{prop}\label{cover}
If one of the eight differences occurs, the three raw cuts obtained by applying the two nominal parent maps have their actual role triple in $\cR$ at their actual key.
\end{prop}
\begin{proof}
The three actual $K$ errors occur in the first lists. Equation \eqref{carry} implies \eqref{lift} with the actual integer parent vector. At each cut the true $J$ error and role belong to the saved map by equality of the two descriptions of the same $Y$ position. Applying \eqref{carry} again recovers the true raw vector. If sorting reversed the maps, reverse the three errors in this second lift. This leaves the parent vector unchanged and reverses the roles, which the second insertion restores. Neither layer discards a boundary cut or requires equidistant parents.
\end{proof}

\subsection{One branch of the actual calculation}\label{example}
Start with the hypothetical difference $U'=(745,-749,-16986,16990)$. The following records are indexed by whole-tile offsets, including offsets beyond the first half.
\[
\begin{array}{c|c|r|c|r}
 j&(x,d,a)_K&E_K&(x,d,a)_J&E_J\\\hline
0&(3,0,10)&(2,4,2,2)&(3,1,25)&(11,4,3,7)\\
1&(2,3,211)&(28,22,19,28)&(1,0,9)&(1,2,4,2)\\
2&(3,3,184)&(19,21,17,13)&(3,0,21)&(11,3,2,5)
\end{array}
\]
At $K$ the two sides of the congruence are $(28118,104954,112022,64826)$. The numerator and quotient are
\[
 (-9129120,-104095680,249924480,-136581120)
 =118560\,(-77,-878,2108,-1152).
\]
The nominal residues $(10,97,70)$ have difference $-114$, giving $\D p=1$. The $J$ cuts read a single 3, the second 2 in a pair and the second 3 in a pair, exactly as required by $K$. Using the quotient as the next target gives the common residue $(15,105,105,15)$ and
\[
 (-34830,48465,-19980,6210)=135\,(-258,359,-148,46).
\]
Now $\D r=25-2\cdot9+21=28$, so $1=27(-1)+28$. The raw key is $(-1,359,46,6)$ and the roles are $(7,1,3)$, giving bit $2387$. Both parent triples are unequally spaced. We have exhibited a necessary candidate, not an occurrence.

\section{Forward exclusion and conclusion}\label{forward}
At a row offset $p$ read the four symbols at $p-1,p,p+1,p+2$ cyclically in the all-low row, then in the all-high row. Determine the role of the symbol at $p$ using the neighbor test, looking two places ahead for the successor of a left double. Pair each role with the prefix count of 2 modulo 11 in \emph{the same row}. Let $\mathcal O(p)$ be the resulting set of at most two pairs.

\begin{lem}\label{paired}
At any positive raw cut the pair of within-row residue and role belongs to $\mathcal O(p)$.
\end{lem}
\begin{proof}
A four-position window meets at most one slot, and crossing a row boundary sees only fixed symbols. Complete earlier slots change the residue by zero. If the cut is inside a slot, this is the only slot whose choice may affect either entry. Outside slots the residue is fixed. The raw cuts of interest have positive index by the dropped prefixes, so the left neighbor exists.
\end{proof}

\subsection{An exhaustive join}
Delete just the last coordinate of the keys of $\cR$ to get a set $S$ of 300 triples. For each $\delta=-1,0,1$ run \eqref{grid1}--\eqref{split}. Retain the offsets $p_0,p_1,p_2$ whenever $(\delta,B',C')\in S$, where $(B',C')=\mathcal B+\mathcal L$. For each choice $(d_j,\eta_j)\in\mathcal O(p_j)$ insert the ordered triple $(\eta_0,\eta_1,\eta_2)$ in a forward table $\mathcal F$ at
\begin{equation}\label{forwardkey}
 (\delta,B',C', (38699\rho+d_0-2d_1+d_2)\bmod11).
\end{equation}
Indeed every row contributes $38699\bmod11$ to $D$. The term $\rho$ cannot be omitted. The choices at different cuts may be independent even if their positions would impose additional restrictions. Thus every actual triple is present, even though some entries may be unrealizable.

To reproduce the scan efficiently, for each carry $s$, type triple and $\delta$, bucket those of the $129^2$ local pairs with carry $s$ by $\mathcal L$, retaining their offsets. For each boundary pair visit the buckets with keys $(B',C')-\mathcal B$ for the requested triples. Equivalently discard a boundary pair only if no requested pair minus a local value equals its $\mathcal B$. This is exact set membership, with no choice of a representative offset. Missing rows mean empty sets.

\begin{inplace}{table}
\caption{Counts in the two enumerations}
\label{counts}
\begin{tabular}{@{}lr@{\qquad}lr@{}}\toprule
Inverse calculation & Count & Forward calculation & Count\\\midrule
Ordered $K$ lifts&14432& Grids $(I,J',s,\delta)$ with hits&1338\\
Distinct middle records&2936& Ordered offset triples&43652\\
$J$ role products&52285& Joint observations&136648\\
Full keys&633& Full keys&983\\
Distinct set bits&334312& Distinct set bits&42131\\
\bottomrule\end{tabular}
\end{inplace}
Intersect the two bit sets at each of the 633 inverse keys $k$ in Table~\ref{counts}. Only 186 keys occur on both sides. Summing the numbers of set bits after bitwise AND gives zero. Thus
\begin{equation}\label{disjoint}
 \mathcal F(k)\cap\cR(k)=\varnothing\qquad(k\in\operatorname{dom}\cR).
\end{equation}
These counts are checks on reproducing the loops. Coverage follows instead from \eqref{grid1}--\eqref{split}, Lemma~\ref{paired} and Proposition~\ref{cover}.

\subsection{Why the example fails}
At the key of Section~\ref{example} the inverse table has 63 triples. The forward table contains exactly $(0,9,6)$ and $(6,9,0)$. For example the offsets $(33048,78535,124021)$ have $\rho=0$ and admit the pairs $(6,0),(9,9),(7,6)$. Here $6-18+7\equiv6\bmod11$. Neither forward triple is among the 63. In particular bit 2387 is absent on the forward side.

Two failed simplifications are instructive. At offsets $(33037,78535,124033)$ and $\rho=0$, the first pairs are $(4,0),(1,2)$ while the other cuts give $(9,9),(1,0)$. Mixing the first residue 1 with role 0 invents a hit at $(0,357,48,6)$ with roles $(0,9,0)$. In the other direction, sorting endpoint maps without restoring the opposite order can keep all 633 keys yet lose 36052 bits with the ordering of Section~\ref{inverse}. For instance it loses $(0,3,2)$ at $(0,357,50,5)$.

\begin{proof}[Proof of Theorem~\ref{main}]
An equality in \eqref{sums} would give one of \eqref{eight}. Its actual raw cuts have $|\delta|\le1$ by \eqref{carry}. Proposition~\ref{cover} puts their ordered roles in $\cR$ and the forward calculation puts the same roles at the same key in $\mathcal F$. This contradicts \eqref{disjoint}. The length-eight argument on the first page now proves both the exact range and minimality.
\end{proof}

\section*{Research notes and acknowledgments}
We thank the researchers in combinatorics on words whose work on Abelian and additive squares gave us our starting point. The difference between matching counts and matching sums led us to reconsider which counts to keep.

We began to ask which \emph{nonzero} differences could survive the choice of weights. Bounding two counts made the question finite. At the last step we needed both a prefix residue and the position of a letter in a double.

We make no claim of priority for this result. We do not claim that this work was carried out entirely by humans. OpenAI GPT-6.3 Astra and Gemini Neon provided substantial assistance. The two authors and the AI systems developed the written proof together. The AI systems carried out most of the Lean formalization.

\section*{Two open questions}
\begin{enumerate}
\item What is the least diameter of a four-element integer alphabet supporting an infinite additive-square-free word? We obtain the upper bound $241774790$. The affine calculation in Appendix~\ref{affine} leaves the global question open.
\item Which four-element integer alphabets support such a word? Can they be characterized up to translation, reflection and scaling that preserve integrality of the alphabet?
\end{enumerate}

\clearpage
\appendix
\section{Proof of the path lemma}\label{pathproof}
We give a finite reduction with no bound on the row distance. All differences in this appendix refer to rows $n,n+h,n+2h$ with $h>0$.

\subsection{The two ends of the path}
First $\D P\ne0$. The idea of forcing divisibility of a gap by prefix residues also appears in \cite[\S3, (3), p.~4]{Sh} and \cite[\S3, (3), p.~6]{GS}. Here the test is to run $0\le i,j<68$ with $i\ne j$ and reduce
\[
 G_i-2G_j+G_{(2j-i)\bmod68}\pmod{15}.
\]
None of the $68\cdot67$ residues vanishes. By \eqref{source}, a zero difference therefore forces $68\mid h$. The common final digit $r$ then gives, on dividing by 15,
\[
 3\D P_{\rm parent}+\D\min(T_r,3x)=0 ,
\]
where $x$ runs over the three parent letters. If $T_r$ is 0 or 90 this is a zero difference at the parent cuts or at those cuts shifted right by one. Otherwise $3\nmid T_r$. If the minimum uses the constant at a nonempty proper subset, its coefficient is one of $\pm1,\pm2$, impossible modulo 3. Using the same branch throughout again gives a parent zero, possibly shifted. The positive gap has decreased by a factor of 68. Descent proves the assertion, which also gives $\D(P+a)\ne0$ by starting one row later.

\subsection{From bit strings to short deviations}
Let $Q_t=\sum_{s<t}q_s$ for the printed array $q$. For stage $t$ put $c_t(x)=-3[t>0][x\ge t]$. For a selected string $b$ define
\[
 L_t(x,b,j)=c_t(x)+\sum_{i<j} b_i,\qquad 0\le j\le k_t .
\]
At any row $x=a_n$ and after $j$ edges of stage $t$, with $v=\sum_{s<t}k_s+j$, we claim
\begin{equation}\label{short}
 z_v(n)=7\min(t,x)+Q_t+L_t(x,b,j).
\end{equation}
Here and below test the direct strings for each admissible index and parity, and include all second strings at stage 15 in the same category. For each string count its ones. One obtains $L_t(x,b,k_t)=q_t+4[x>t]$. At $t=0$ this is immediate. At a transition use
\[
 7\min(t,x)+4[x>t]=7\min(t+1,x)-3[x\ge t+1].
\]
This proves \eqref{short} by induction. At the final vertex $\sum q_t=97$ gives the required endpoint. For every $j<k_t$, subtract the minimum of $L_t$ over the entries from its maximum. The result is at most 6, and at most 3 for $t=0,15,30$. Test that no last edge of a stage except possibly the final stage belongs to $\cW$.

Set $C_t(n)=P(n)+\min(t,a_n)$ and $e=\D C_t$. By \eqref{short},
\[
 F_v=7e+\D L_t(\,\cdot\,,\,\cdot\,,j).
\]
The error is at most twice the spread. Thus only $e=0$ at the three narrow stages, and $e=0,\pm1$ elsewhere, need testing. The stages 0 and 30 have nonzero gap by the preceding descent. The last edge at 30 also has the same sign at the final vertex since there $F_{394}=7\D(P+a)$.

\subsection{Why a shared digit leads to the second string}
If $e=0$, the three letters must include one below $t$ and one above $t$, since otherwise we obtain one of the two forbidden endpoint zeros. Suppose $68\mid h$, with common digit $r$. Put $g=G_{r+1}-G_r$, $a=15T_r$, $b=15T_{r+1}$. The letter at that digit above a parent letter $x$ is
\[
 g+\min(b,45x)-\min(a,45x).
\]
Consequently $g<t<g+b-a$. Adding its clipped contribution to $H_x(r)$ gives $G_r+g+\min(S,45x)$ with $S=a+t-g$. The parent equation becomes $45\D P_{\rm parent}+\D\min(S,45x)=0$. A single branch throughout is impossible. Since $1,2$ are units modulo 45, the same subset argument gives $45\mid S$. For $0\le r<68$, $1\le t\le29$, retaining $a<S<b$ and $45\mid S$ gives exactly
\[
 r=2j,\quad 1\le j\le29,\quad t=15,\quad S=45j.
\]
Divide by 45 to obtain a zero gap at parent stage $j$. The three child strings are precisely the second strings of those parent records. If the same step occurs again, $j=15$ and the two strings at that stage agree. This proves by descent on $h$ that it suffices to check every direct zero triple both in its own stage and as a triple of second strings at 15.

\subsection{The complete local loop}
For $r=0,\ldots,67$ form $\mathcal S_r=\{(\sigma(x)_r,H_x(r)\bmod45):x\in\cA\}$. For $t=1,\ldots,29$ and $0\le i,j<68$ take $k=(2j-i)\bmod68$, $c=(2j-i-k)/68$. For every $(x,u),(y,v),(z,w)$ from $\mathcal S_i,\mathcal S_j,\mathcal S_k$ compute the representative in $[-22,22]$ of
\[
 150c+u-2v+w+\min(t,x)-2\min(t,y)+\min(t,z)\pmod{45}.
\]
By \eqref{source} it is the actual $e$ whenever $|e|\le1$. Keep zero only if $i\ne j$ and $\min(x,y,z)<t<\max(x,y,z)$. Keep $\pm1$ only if $t\ne15$. Discard the rest. Verify that none of the retained digits calls \eqref{rec}. Try the eight triples of parent parities with one exception. If $e=0$ and $i=k$, require opposite endpoint parities, since $68\mid2h$ but $68\nmid h$ forces $2h/68$ odd.

Read the three direct strings using the categories of $x,y,z$. For every local edge $j'$ compute $f(j')=7e+\D L_t(j')$. Test $f(j')\ne0$ and, at edges of $\cW$, $f(j')f(j'+1)>0$. For $e=0$ repeat with the second strings at stage 15. In computing $L_{15}$ replace each letter by $0,15,30$ according as it lies below, at or above $t$. Use edges $\sum_{s<15}k_s+j'$ for $0\le j'<18$. Counting each second test separately, with no further merging after forming the $\mathcal S_r$, gives 704880 triples, 10014992 left-endpoint tests and 1760576 sign tests. All pass. The direct loop covers every small gap except the common-digit zeros already handled by descent. This proves Lemma~\ref{walk}.

\section{The affine class of the displayed labels}\label{affine}
Let $f(x)=ax+b$ with $a,b\in\mathbb Q$, $a\ne0$, take positive integral values on any eight consecutive terms of $u$. All four labels occur there. Thus $341746a$ and $241702883a$ are integers. Since
\[
 45651437\cdot341746-64547\cdot241702883=1,
\]
$a$ is a nonzero integer. The new diameter is at least $241774790$, so the largest label is at least $241774791$. Equality for this maximum requires $|a|=1$ and smallest label 1, giving only $x$ and $241774792-x$. This argument uses the specific differences above.

\section{Recomputing the finite tests}\label{replication}
\begingroup\small
Run these commands in the independent verification package. The full check uses NumPy for the grids. The table file belongs to Appendix~\ref{tables}.
\begin{Verbatim}[fontsize=\small]
python3 -B word.py 0 8
python3 -B verify.py --trace --stress --tamper-test
python3 -B read_tables.py /path/to/tables.tex
python3 -ISB from_paper.py /path/to/tables.tex
\end{Verbatim}
These commands query the word, verify the proof data, decode the tables and repeat Sections~\ref{inverse} and~\ref{forward} using only the tables and the standard library. The last run keeps 5640 ordered middle records. The second run regenerates the full catalogue before comparison, rebuilds the forward sets and checks rejection after flipping bit 2387 in a copy. In \texttt{word.py}, G stores increments of $G$, and U stores $T$.

Try \texttt{python3 -B boundary.py} to check the cut convention. The 633 keys split into groups of sizes $(137,330,166)$ for $\delta=-1,0,1$, respectively. If we omit all whole-tile starts ($a=0$) from both lists in Section~\ref{inverse}, all keys survive but 18607 role bits disappear. Omitting instead all second-half starts ($a=L$ on doubles) loses three keys and 14258 bits. At $(-1,-405,240,1)$ these omissions lose $(1,2,1)$ and $(1,27,0)$, respectively.

As regression tests, compare all 4624 terms of $\sigma^2(30)$ with the digit algorithm. Expand rows $0,1,30,166,2070$ and their successors. For offsets $0,433,N-4$ in each chosen row let $x$ be the absolute position. Compare local tile expansion with 2048 individual queries in $Z$ from $\max(0,3078x-6384)$. All 30720 agree. Row 2070 tests two successive digits 30.

The \href{https://github.com/smilexiaoyu/four-integers-additive-square-free/tree/144d71ea821b871700de7f1a595cbfeec4bdabb6}{R29 manuscript and Lean verification sources} were publicly documented by 13 December 2026 (UTC); see the \href{https://github.com/google-deepmind/formal-papers/issues/106}{contemporaneous record}. The Lean proof uses the same labels. In \texttt{InfiniteWord.FourPositive}, \texttt{realizes} and \texttt{adjacent\_sums} refer to the named \texttt{word}. The declaration \texttt{four\_positive} bundles the existential statement, \texttt{every\_eight} gives the window assertion and \texttt{minimum\_cardinality} treats positive alphabets. The integer version is \texttt{InfiniteWord.R27.sharp}. These formal statements are separate from the finite checks above.
\endgroup

\clearpage
\section{Complete construction data}\label{tables}
All unmarked continuations are concatenated. Digits in the first tables are literal. Where a compact digit is specified, use its zero-based index in the following alphabet.
\begin{center}
\texttt{0123456789ABCDEFGHIJKLMNOPQRSTUVWXYZabcdefghijklmnopqrstuvwxyz+-}
\end{center}
\newcommand{\sourcehead}{Prefix arrays and distinguished edges}
\newcommand{\templatehead}{\noindent\textbf{Seed and six images of length 129.}}
\newcommand{\repairhead}{\noindent\textbf{Base images and patches.} A suffix digit denotes the following difference $d$.}
\newcommand{\slothead}{Placement and the fourteen pairs}
\newcommand{\slotinfo}{\noindent The stage lengths $k$ and increments $q$ are indexed by $0,\ldots,30$. The next array $o$ has 14 entries. Read the 394 compact digits below it in order, ignoring row addresses and spaces. Start with $b=0$. For a digit of value $14d+j$, $0\le j<14$, first increase $b$ by $d$, then place type $j$ at offset $387b+o_j$. Thus E, F, G give starts $433,864,1287$.}
\newcommand{\variantinfo}{\noindent Each record gives type, length $m$, then $\lceil m/3\rceil$ compact digits for low and the same number for high. Expand each digit as $x+4y+16z$ into $x,y,z\in\{0,1,2,3\}$, in that order. Trim each string separately to $m$ symbols.}
\newcommand{\lookuphead}{Indexing the bit strings}
\newcommand{\lookupinfo}{For each stage $1\le t\le29$, list the \emph{distinct} pairs $(\beta_t(\sigma(x)_r),r)$ with $x\in\cA$, $0\le r<68$, omitting the recursive case \eqref{rec}. Sort by category $0,1,3$, then by $r$ in increasing order. Index this list from zero. Thus $t.j$ refers to local index $j$ at stage $t$. Each line on the following pages starts at the address printed on its left. Use the ordinary entry for even parent index $m$. For odd $m$ replace the entry only at the addresses below.}
\newcommand{\lookupdemo}{Split each six-character entry into two triples. A triple of compact digits $a,b,c$ represents $a+64b+4096c$. Take the low $k_t$ bits of the first number and the low 18 bits of the second, least significant bit first. These are $D_t$ and $E_t$. No table is needed for stages 0 and 30.\par\smallskip For example, $n=0$ gives $a_0=30$, $m=r=0$. At stage 1 the pair $(3,0)$ has index 51. The entry \texttt{Z-0tBj} starts with $35+64\cdot63=4067$, giving $110001111111$ in slot order. For $n=70=68+2$, stage 15 calls stage 1 of row 1 and reads entry \texttt{01.052}. Its value is \texttt{pz0fQ-}. The triple \texttt{fQ-} gives $100101010110111111$.}
\newcommand{\querydemo}{\par\medskip\noindent\textbf{A query using both patches.} Compute $u(33254284044)$. Euclidean division gives
\[
 \begin{aligned}
 33254284044+228&=114\cdot291704248+0,\\
 291704248+54&=27\cdot10803863+1,\\
 10803863&=70N+76217+6 .
 \end{aligned}
\]
Slot 195 starts stage 15. Its digit \texttt{N} raises the accumulator from 195 to 196 and selects type 9 at $387\cdot196+365=76217$. As $a_1=11$, the entry used above comes from $(3,1)$ in stage 1. The first bit for stage 15 of row 70 is one. Thus we use the high string. Its first four digits \texttt{YcoA} give $202212203220$. Positions 4 through 7 read $1220$, and position 6 is the second 2. The $J$ tile has $d=2$, $m=9$. At the next four cuts, starting two places before $291704248$, we read $2+J_2[8,12)=0332$ modulo four. The queried 3 is the second one, followed by 2. The $K$ tile therefore has $d=3$, $m=26$, so the final symbol is $3+K_3[26]=0$ modulo four. Equation~\eqref{labels} gives $341747$.}
\newcommand{\checkhead}{\par\medskip\noindent\textbf{Index checks.} Table~\ref{indices} separates the three categories. In all there are 3263 ordinary entries and 80 replacements.}
\newcommand{\stagehead}{Stages}
\newcommand{\stageinfo}{\noindent\small Address $t.j$ followed by consecutive entries. For odd parents apply the replacements above.\par}
\newcommand{\indexchart}{\checkhead
\begin{inplace}{table}
\caption{Ordinary entries by stage and category}
\label{indices}\setlength{\tabcolsep}{4.8pt}
\begin{tabular}{@{}l*{15}{r}@{}}\toprule
$t$&1&2&3&4&5&6&7&8&9&10&11&12&13&14&15\\\midrule
$\beta=0$&34&51&55&55&55&58&58&58&61&61&61&65&65&65&39\\
$\beta=1$&17&4&0&0&3&0&0&3&0&0&4&0&0&3&1\\
$\beta=3$&63&63&63&63&62&62&62&62&62&62&60&60&60&60&30\\
\bottomrule\end{tabular}
\par\smallskip
\begin{tabular}{@{}l*{14}{r}@{}}\toprule
$t$&16&17&18&19&20&21&22&23&24&25&26&27&28&29\\\midrule
$\beta=0$&68&68&68&68&68&68&68&68&68&68&68&68&68&68\\
$\beta=1$&15&4&0&0&2&0&0&3&0&0&2&0&0&3\\
$\beta=3$&44&40&40&40&38&38&38&35&35&35&33&33&33&30\\
\bottomrule\end{tabular}
\end{inplace}}
\let\bitdemo\lookupdemo
\renewcommand{\lookupdemo}{\bitdemo\querydemo\indexchart}
\subsection{\sourcehead}
\begin{Verbatim}[fontsize=\tabfont]
G     0   0  11  11  12  12  20  20  21  21  26  26  27  27  29  29  30  30
     38  38  39  39  41  41  42  42  53  53  54  54  62  62  63  63  77  77
     78  78  89  89  90  90 104 104 105 105 107 107 108 108 122 122 123 123
    128 128 129 129 131 131 132 132 143 143 144 144 149 149 150
T     0   2   2   4   5   7   8  10  11  13  14  16  17  19  20  22  23  25
     26  28  29  31  32  34  35  37  38  40  41  43  44  46  47  49  50  52
     53  55  56  58  59  61  62  64  65  67  68  70  71  73  74  76  77  79
     80  82  83  85  86  88  89  90  90  90  90  90  90  90  90
W     0   1   2   4  13  14  16  27  29  42  44  55  57  68  70  82  96  98
    108 110 121 123 137 139 151 153 164 166 181 193 195 196 210 211 213 214
    222 224 225 235 236 238 250 252 261 263 265 277 279 290 292 301 302 304
    314 316 326 328 339 341 352 354 364 366 376 378 389 391 392 393
\end{Verbatim}
\templatehead
\begin{Verbatim}[fontsize=\tabfont]
seed dcaceacbdcbcacebfadcbceacafadceadcacbcacebfa
a    313300201300100201223220331220131200322022101121133213022113032200132011220120
     011203001332110020032022100230022322022132330112003
b    201213001033200331330211332303321131101131121323301122330021132133013231122322
     033112032021023300230011330013233033233132022113032
c    022330332300133221223220030010302301210020331322110033133031203313012113112233
     033231202132100230132330200332330331233001002301332
d    130332330022103220221133233002032201002003010023301122302003323303313032212233
     132203002322022330332302003323303313323300221310032
e    021101300100200112230231011220102322122013303120332331102310223002031120100203
     001131121103110021031123220331232212200121011332212
f    132200323301303320030122022320123200100310123002001003320322003002001220223221
     220010212300201022120100211332022122032200323303312
\end{Verbatim}
\repairhead
\begin{Verbatim}[fontsize=\tabfont]
J    022110131101211013110033230
J1   2211013110121101311003020332211013110121301003132311
J2   033201312110210031
J3   00332101322100
K    012023212320323130313212023130131213101201031321202132302321202123121012131032
     312102123020103101210131231303132120
K3   2010203013120231210121310313212023213230323130131202
\end{Verbatim}
\clearpage\subsection{\slothead}
\slotinfo
\begin{Verbatim}[fontsize=\tabfont]
k     4  12  13  15  13  13  14  14  12  13  16  14  13  15  14  18  11  14
     14  13  14  13  12  12  12  13  13  12  12  13   3
q     0   2   2   4   3   3   4   4   2   3   4   3   3   4   4   5   2   4
      4   3   4   3   3   3   3   4   4   3   3   4   0
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
o    46  90 126 365 343 365 243  86 365 365 236 236 134  46
000 EFG3IJHTKLFH IJG8NOKNPHTK FOKEFG3IJMNO KNPMNOKFQKNP HTKFOKLFHIJM NOKNPHIJG8NO
072 KLFHIJHTKLFH IJMNOKNPHIJM NOKLFHIJMNOK R9PHTKFOKLFH IJMNOKNPMNOK FOKNPG3IJMNO
144 KLFHTKFQKR9P HTKFOKLFG3IJ HTKLFHIJMNOK NPHIJMNOKLFH IJMNOKNPMNOK FOKNPHTKFQKL
216 FHIJMNOKR9PH TKFOKLFG3TKF OKNPHTKFOKEF G3IJHTKLFG3I JG8NOKNPMNOK FQKR9PHTKFOK
288 LFG3IJHTKLFH IJG8NOKNPHTK FOKLFHIJMNOK NPG3IJMNOKLF HIJG8NOKNPHT KFOKEFG3IJMN
360 OKNPG8NOKFOK NPHIJMNOKLFH TKFOKR9PG3
\end{Verbatim}
\variantinfo
\begin{Verbatim}[fontsize=\tabfont]
 0 212 yMmhKJlDNmWVXhayAhrhDlFV3QDRxphGC8KlF23cYk9yMmY+y+DB1VhCuAwpx8y+yz+Wq13+Kw3MRF
       jNwAV93c+ehrhDlFV3IjJxphOiYMlFeZ68CX+Kw8y+yDhfVhCuAwpx8y+yzyYsX3
 1 257 u3EKFq+y+jerieFlZzGmWicBJ68V3b+zUut6r5y+S2DXkDleFlV+O2JFOH312bkSKAfh9qpfFV9dmW
       S91oGTH9ohiMlsy+yD2rE2lFhzGw8C4ZRaYV3b+zUmtarb+yUej9CjFeFlVyQARFIPZfe5CUMWfhXs
       x1lV97wWSX1oGTH9
 2 189 uDlF8vWGz+WEQWm4oR1ZmxptEc+DuA32lFBwpxtx3I7CjepRpBCfehvA1dnWGmBoDlFenAQz+WEQWm
       4oR13wpxtEc+DuA32lFBwpxtphOdkD8xJxZk12BnYfdnAQwZ
 3 223 WamWiFVAP3nByzOzElr5rbjFb+WrsJxbkoNoe1lmGzGxpxtAKpsy+W4herx3oA12JWFbCeFlVx0W6w
       AiFVAP3nByzOzElr5rbjFb+WrsJxbkoNoWfFwQzQpxptWKps+yAaherphuA12J8l5ieFlVx0
 4 245 IR8Jphmxp7lamqBaj6lmtZrxyMNKNsyMmhKJlDNmWVXh4y23r3jFlVhGDRpx3IiYMlF8h48C1+KoAy
       +yj3IR8JxZmxp7lcos36jcFwtBrp+KNMNqyMmhKJlDNmWVX3c+ehrhDlFVZGjJxphGkYMFlYh48C1+
       KwAy+yj3
 5 107 W4uWElVSl2D4213+1sXE8a5rJZMpAsIfaG93AaoAiFVUFeD4efB+fq9iY6brRZKpAqO1cIfB
 6 104 yI2JFOH312bEUKA1BXsp1lV17w8S91oGTH9yQARlGPhfe5iSMWfZ9qpfFVXdmYU91oGTH9
 7 309 eXFuGzGxpxtYMpsy+Wa32rphuWfeRAl5EeFlVxGmtA3kY+yE2lFVlFeTm8y+iq313oGCkHA+jMmtx1
       VJMNwpx9scmq+8y+yv39Cz2Phe9loQzQpxptWMps+yA432rphmWfeRYFbkeFlVxGmtWhC8y+ieFlVF
       lYTmY+yEshfhuGCkHA+jMmtx1VJMNwpxfq6uq+W+y+v39Cz2Ph
 8 197 W4wAElVAP3nByzOzElr5rbDl5yYrqRp5CuNuA1lmGzGxpxtAKpsy+W4herx3oA12J0Y6wAElVWHhvZ
       +zIziFrbr5Dl5yArqRp5CuNuWfFwQzQpxptWKxq+yA6herx3we12J8
 9 208 WcmWiFVUFej621ByXs9iY6brRBKpAqG94Q1hzKAw84oAC8qyM8tYElDlmaYkch4S632fF2YcoAiFVU
       Fejcefhyfq9iY6brRZMpAsG94QXhzKAw84oAC8qyM8tYElDlmaYkch4S632fF2
10 234 84wAElV2bDcYMmuP16C4QF7y+bU83w56ehr5bNAnbZ+nGW6PzGSF2D4eXZ+1sXE8a5rJBKxWsQXcGf
       A4wAElV2bDcYMmuP16C4Ql7y+bUAhmb483r5bNAnbZ+nOAaHzQUlejcYfhyXqfC8a5rRBKxWsQXcGf
11 234 WamWiFVY5D48KwoHf4k6QF7y+bUeBwb4e3r5bNAnbZ+nGW6PzGSF2D4e9Z+Xq9E8a5rJhKpAsQXcG9
       8amWiFVY5D48KwoHfakcGld+y5UYhmba23r5bNAnbZ+nIAaHzQUlejcYfhyXqXE8a5rRBKxWsQXcGf
12 229 ElDlmaYEcB4Sa321lCehe1231QIiY94cIz8auAiFVY5j48KwoHfakcGFd+y5S8hm5683rb5NWnbZ2E
       lDlmaYEcB4Sa321lCehe1231QIiY94cIzY6wAElV2bjcYMmoP1cCcIFdy+5UehubaYhrb5NWnbZ2
13 155 yMmBMJlDNmWVX36+W3r3jFlVhGjJpx3QkYMlF8h48C1+KoW+y+j3+Kw3MRFjNwAV9Ba+ehrhDlFVZG
       DRxphGkYMFlYh48CXyMmY+y+j3
\end{Verbatim}
\clearpage\subsection{\lookuphead}
\lookupinfo
\begin{Verbatim}[fontsize=\tabfont]
01.010 G40Ia4  01.012 G808i2  01.105 S-0Rdh  01.109 S-0wdv  02.016 W80a98
02.025 090IW6  02.055 St1jkh  02.111 qV1dkk  03.028 ee0I16  03.031 ee0YW6
03.041 Gq0WX6  03.056 yN7vNy  03.060 yU7Zwz  03.072 Sl7ZUz  05.014 380WY9
05.110 lr1fwl  06.005 8Q0GO5  06.099 pl3Jth  07.006 4n0KX4  07.030 aI0KK4
07.060 +v3+Ds  07.100 vV3hjk  09.002 8C0i28  09.098 B-1-go  10.011 GX14e3
10.036 i808XA  10.067 lmFfw+  10.107 ZTFthg  11.009 0D0Oe1  11.013 0L0Gu8
11.024 Wa0aX2  11.108 ph3T+i  11.112 Zz3pFp  11.124 pR3c-o  12.064 0B0GO9
12.097 xw1g+v  12.113 xw1Z-g  13.000 8o0GeA  13.004 0j00g5  13.098 ph7sLx
13.102 xg7cRz  17.038 KO0YG3  17.074 xr3rJx  18.039 CI0295  18.051 Gm12Z4
18.071 -U2-Ay  19.044 CG0g21  19.048 S00WF0  19.060 CG0i82  19.075 tp1fs+
19.077 Nx1fwt  19.085 tT1wvw  20.006 S20aP0  20.046 iG0aD0  20.077 N-2dsp
20.096 Nl3jgz  21.007 4C0aC2  21.095 +U1Z+j  22.064 450iW2  22.087 -w0vds
23.002 C402u4  23.042 C400U1  23.075 -w0wFp  23.091 -v0NUp  24.003 070We6
24.089 p-0V3z  25.052 h00iA0  25.077 xt1f-g  26.066 Wo00w1  26.086 h-1f+w
27.015 4O0CG5  27.095 R-0Jxr  28.056 450AH1  28.079 -w0wNp  29.054 4E0YW3
29.058 2E00J6  29.062 690aG6  29.081 zz1pJl  29.083 xz1DFz  29.085 T-1J-g
\end{Verbatim}
\lookupdemo
\clearpage\subsection{\stagehead\ 1--5}
\stageinfo
\begin{Verbatim}[fontsize=\tabfont]
01.000 G804e6 G40Y1A a00YS0 4804aA 090A64 480YA4 a000QA G402YA 0A0CP0 480i44 m00qG8
01.011 480OW9 m000D3 4204YA m00WO6 480aQ0 090GL4 480AW6 G10Wg1 440YL0 060iW4 K004eA
01.022 060uG8 440u28 G40IW6 480CW6 090C46 480u28 060gW4 440gA0 060YM0 480KM0 G20C86
01.033 0608eA z00fU1 c30r56 i30+n0 o50fv4 l00+D0 n30l34 x00Qj4 t00VB0 q60Uf4 Z50cd1
01.044 R10UK6 Z50TL4 c90fb6 T10z46 Z50F36 q90tH1 N20ZEA Z-0tBj pz0fQ- dl0+H+ +h0Z+k
01.055 Vh0+3l -g0rhy ty0N6- q-0Z+h Vy0RL+ dl0Qtv ts0Vpu -i0cwt tj0+Dk -o0-Ay J-0pNv
01.066 tw0ZNx q-0Dw+ vt0dkh Z-0xMy Vk0Dst q-0V8- -u0g+h sl0slu zh0gk+ dl0Edz yx0-og
01.077 yx0jD+ q-0fvl Vw0wzo rl0Ef- +y0tBy P-0M+h Vy07Rx kl0jNw L-0b7- +v0vFk dz0FO-
01.088 -g0szg ly0xuy +h0+ml 7-0dRr -q0vo+ yx0-Op Nt0g+v -u0swv -g0jNv Vh0Fu+ xj0bht
01.099 hl0rps -q0PQ- -o0-uo g-0+Js kz0-oq -i0Mzr yx0+pq Fx0g-i 7-0ctp sx0huz pt0xgj
01.110 tp0Qvl q-0Uxu -q0b+h yt0Nvk
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
02.000 e00Aa1 0A0OW6 W400c9 180WA3 G802K6 W10A19 440Cm8 0O02L2 e008L8 K0043A 880WA9
02.011 C00oG8 K00CA8 e000U2 G20q28 G800gA W10Ym4 0I00QA 420g0A 0902g1 O00e29 840AY8
02.022 0604v0 0C02n2 8G0Y19 e00Wa6 W10WL8 110qA0 W804e6 G20Y4A C00g48 820a13 0Y0mP0
02.033 820g88 090YB0 1W0m38 810CG5 G802O3 600CWA a00A49 8202M8 060WOA 0O0A15 4404Y5
02.044 840g0A 0a0C26 8802O5 4G0g28 e00Ae1 090GY6 050o28 QI0tH1 B90-O0 fY0vf8 cC0F66
02.055 xo1Voy -C1bVp -A1cwl Rr1hFy VB1lBw -A1xhg C-1gg- qt1dli xB1dTw -m1Vvg m-1cB-
02.066 xn1Pzh Rp1p7x -61+Zp q+1BQ- it1Mg- hs1Df- -C1B-o K-1wn+ Rr1wTw pF1tgw z71-Ah
02.077 5-1BP- o+1hkk -C1xKl -I1-uq qz1gQ- hN1g+h it1dFy -C1lso yv1Zv+ Ry1NO- xo1B+v
02.088 -A1lvu qV1gP- xn1lEy xZ1VAz Mt1c+p yd1fvx xn1hyw St1dTy -X1-gq e-1fb- O-1J+w
02.099 qt17+y -a1+hg S+1czj +L1tro pF17ly Nh1+hg i+1gg- +Z1gwl xE1VHz Vq1+po a-1fvt
02.110 ql1Zg- q+1dFs -31zro hr1fvl Zx1lbw St1jPt -K1gsl -m1PVh
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
03.000 CK0A91 mH0q28 G62uW4 WY2AB0 Wm2YQ0 CY08K6 CA0OK1 C122M2 0O30g6 0C3gG1 2e24e6
03.011 G912a6 S402Q4 aW1YK1 0D20gA i80GY6 2a12O6 S400g3 8q0I58 8G32e6 690YB0 4e1A26
03.022 0v0IW6 0o2gm0 4K1i0A iW0e46 C03A46 O42CL0 eX0I86 0n1oK0 4912N0 eX0Y46 i10oY0
03.033 SW0gO0 0C30g6 0I32O6 QW0eC4 4n0Ga9 G702eA i20I16 0D10s2 mm0We6 CC0I89 W612a3
03.044 e22mH4 S40AJ0 SW0Ya1 Ca0AW6 0A30c5 i20A31 0J1Cc0 Wg02i2 y00AA1 4Y1CY8 0m3u44
03.055 t77FRp yU7vUy xR6Vrg jV5rvp sd7fwt yN7ZUz -H7+Jw +J7sO- -67V3z i+7BVy Zx7+Mr
03.066 Vi7P+j lJ7-qq Rr7hfz it7gdl Nz5vI- l77wlu yh7ZNz 7x7zhi tL7Fix qV7fwt i-6ptg
03.077 Rl6ctp yj7dyp m-7gtj iz7JQ- q+7pdh VV4-2t l77vlu 3-7xjg pU7Rit B+7Ne- tT6VBh
03.088 RT7jry vl5lik yp7bvl lB7-Ap yh7xKz -57la+ cV7zW- -67-Kj Sz7Jw+ pz5fdt wy7kxo
03.099 kl6E-q Jx7gwz VF5Qd+ Fw7wRp -c5-gq zD7+vg pT7f-g RF7rUh -37xBk Sz7Qf- nz7d7z
03.110 Q+7dkh xv6vlu SV7wwy Vj6Qdt -u5kix VD7xLr iz7Bf- Z-6Z+y
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
04.000 450272 0L0CWA K80gA0 4m0872 0L0AWA f00gA0 K10gG2 0c0CWA K10u48 460uG2 m40CA1
04.011 WK0A8A 4A0g05 a40293 0D0AG6 q00gA0 4O0o84 m40Og0 WK0CWA 4C0g06 q00253 0M0A8A
04.022 4C0g06 4608D2 We0A8A 4C0gY0 450u22 0b0AGA K20qY0 4608f2 mG0A8A q008f2 q00iI0
04.033 0L0CW9 f000cA q008T0 CW0gG8 GC0A4A 4H0iW4 K40oW1 GA0C46 WA0o88 a10uC0 WI0C8A
04.044 K808P4 4504f2 G50Cu0 WO0A8A K80g24 a40q42 G60Ae8 a80o28 K20i41 0L0AWA q002D1
04.055 -b1lhg -n1+Bv xr1UFw +v1g+p -b1wUh -q1tDv xp1Fpw n-1Mc- -J1hxo -S1lBj xs1Vuv
04.066 E-1gk+ -Q1zyg -q1+By xF1Tdv q-1fg- VN1zfp Vs1zvg xR1RFv ht1Zw+ -g1Q-u -i1tBw
04.077 ht1Zsx n-1Bw+ -c1zBh Vj1tpg ls17xw S-1gZ- -M1xho -u1tBh yt1FZx kz1Rlg td1pQ+
04.088 -Q1zBs Nt17lw q-1bg- -M1+vo -n1+Bp dt1Fkw q-1cg- lN1xvo -q1zBy st1BVw kt1cE-
04.099 -L1zrg Vd1+Zh pt1cvx E-1gkz tU1+Zp -u1tBy xj1Tvp +j1klq b-1Qwt Vr1lJh kt1J-u
04.110 +d1vxi VN1+ko -S1+Pv +s1rpv xF1bwz -b1+vg -q1xBj -u1Pkz
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
05.000 0L00gA e40GOA W30m31 0g0Ib0 320YX4 0P00b9 O10Ym4 O10AX2 C10oW1 We02q2 340AWA
05.011 L004e9 0702e3 0Q0A38 8Y0Wc4 WC0Ai0 0B0AWA f00gm0 e80433 070YY8 0E0W55 8C0m38
05.022 0q00M3 0n0e68 3102u8 W508Z4 GC02e9 e200gA WO0IO2 0i0AWA e10g28 e408y0 0B0A38
05.033 eW00h1 0c02e9 0u0YZ0 3402e3 e802Z4 GI0GL8 0i0g28 320AWA 0E0g06 GX0YWA O10o22
05.044 0700f6 W30YJ0 J00gA0 8m02g8 G60um0 0B02YA 830a15 S00WT0 0L0gA0 8C0Ke8 4K00DA
05.055 3d0gc5 ep0gZA my0EU4 p+1h7z st1Jxw +d1Vhg B-1Dg- lp1pZl lp1tO+ xs1Q+k xr1Zlv
05.066 pz1pwy -b1Z-q xs1Zzp xd1vbl pl1Uvw -D1-ar xr1Fdh Ut1Qly J-1Ttg ls1Pxw hx1fU+
05.077 xs1Bwx pt1gf- lr1Qc- h+1wxq xp1doz Z-1xez -o1vxo xk1-Ah k+1c-o J-1xJy -o1xhu
05.088 hV1vxo jt1+6t lp1g-u -q1lkg Rl1gwx xs1-Ay J-1gFz lp1gg- xp1-go xF1b-u pt1lJy
05.099 -n1lDw h+1Zkx xw1g-g Z-1dUv Fz1lBp xs1gtp B-1-iu px1Rlg Vp1ck+ xp1fdl xw1lZv
05.110 st1g+k S-1-gi Rx1vZz xr1juz pt1lBj Q-1Zxp xp1vwp +T1ZVy J-1Zxy b-1gxp
\end{Verbatim}
\clearpage\subsection{\stagehead\ 6--10}
\stageinfo
\begin{Verbatim}[fontsize=\tabfont]
06.000 J20m23 5C0WK6 8e1WH6 D400Q3 4a1263 0i1GH5 960g09 OC00v8 Z202eA 8Q0Wu4 1X1A38
06.011 WC1GB4 Q802D8 WJ0W71 p00Yu0 8X1Ki0 8J02e6 S200gA 2Y10BA 2e1A8A m90m38 8D0gA0
06.022 Q10KA8 0i1GO6 CW1Yg0 W51C68 eW10E5 C50gm0 3W12u8 OW1mB0 0w00gA HW1K8A 6I0WE4
06.033 WS08H5 8X1mX4 ZG0m34 B40OWA EW0q81 f80WX9 WS0WL4 S102eA 0P1iW2 0T0Wg4 v00iY0
06.044 OC0Gu1 e11CI1 WY1W65 B10gY0 J108KA 5e02eA OO0G6A 8a10gA WB0Wh0 eI00M3 J10gC0
06.055 B01aY1 GZ0Wk0 0T0OI2 Vr3jlo Rt3b+h -b3cvt zF3vFv -b3hlq J-3Zwz VN3Qrt +d3cJ-
06.066 Z-3fzp pt3Jf- -b3Qhl E-3Rbl rx3+ku xp37Q- zk3QVv dz3Bdl -i3lwg R-2Mtr J-3Twj
06.077 -q3-Av ld3zjg h+3RE+ hl3sRs rl3Es+ vl3hhr Z-3Zpz B-3syj kV3dli Vd3jzo p+3ZUz
06.088 lk3xho jl3Qrl -b3lhu J-3sBz Fz3vol Uz3kgt -i3lBp J-3Zwz VN3f+p vx3pJ+ v+3bwt
06.099 xk3J+p Rl3D-i R-2Mty -b3xyg hl3Jb- B-3-Op xh3-2x Rl3cw+ J-3Jwx tj3zpo +h3luh
06.110 J-3Jwx Rz3fzy g-3lbk Ul3Ryy ld3vlq ht3ZE- hx3cB- D-3lDk lh3xyu R+3pys
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
07.000 KW14L4 We1qe0 4J0863 HG1274 1u0CE0 iG0G65 0S1K34 CH08b1 2q0GXA 0o10g5 0U0a54
07.011 WM0W56 2m1iI0 F00I34 I81Ke4 4e1CQ0 q10KC4 0q1aC4 eW1856 8S0AB0 BW00B6 891WM4
07.022 4i0CD0 710i24 8f0OC8 GC1AJ0 S10CC4 i20Ce4 0u1Ci0 c10YO4 0n1GL4 S10AJ0 B014C9
07.033 C904K5 4O1iC0 GJ0KG5 MG0Cm4 GS04g1 Gu0iC0 S20KW6 C308S4 BW0iY0 0f1eG5 u10O34
07.044 4e1Wg1 0n1YD0 WP04e5 3G1O54 SG08P4 Ca0aZ0 S10A34 SG04P4 8m1Cc0 1m1K86 0c14M4
07.055 G70Wc1 1m1An0 d004L4 -J3dbz P-3Ru+ -Z3-Cs VV2-Aw -D3+3+ c-3fh+ -b3sRy hx3gwl
07.066 -n3gd+ 7-3gf- Tz3xJs pz3jux Vy3R7+ M-37g- wV3tpu vl3btk lV2Q-i q-3Jb- Ux3xJk
07.077 yV3cjt Vy3lY+ Z-3FFr yt3vpv -v2Tdk Vy3+ho S-3pO- y+3-Ow wl3f+k xk3tru ls3dX-
07.088 -u3lZk -f3P+h L-3gF+ yt37D- xy3TFk yV3rgl i-3zho S-37g- xx2+Jk -y2VZk B-3gc-
07.099 +h3gQ- tj3hlq S-3+hg J-3Vhu dz3rH- +r3wFw -n3Fql Vw37d+ u-3cc- Nz3FRs Fx3Dvx
07.110 Q-3w+i P-3Jc- J-3cVh Rx3gsl B-3kit xd3wK- dz3tiw sl3c+s lR3bZ- L-3fc-
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
08.000 C00iC0 W40Y46 O004u1 X00g22 0502X6 I00AO8 X00i82 410i0A 0O0YW6 A00W3A 440g05
08.011 240gW1 0500w4 A00239 110iA0 W40YW5 280a13 180CY2 H00g28 840ae4 A00A38 A00gI0
08.022 140i05 K008v0 600i24 220Go1 W10Wg4 W40m16 050eW6 K00i48 210gG1 240e1A O00i0A
08.033 C00I32 0O0OW6 0302IA 440gW8 A000B6 W40qY0 030YK8 C00IA1 W404Y6 0O0K2A e00AG3
08.044 210i09 440Wn4 0604H3 600AZ0 0O0W93 0500E6 2200bA 410q84 060q24 0C0aX8 C00iK0
08.055 210g06 O00uA0 0O0CW3 iO0Mg9 YE0fc6 iO0gQ6 ly0zAz wx0c+h q-0bc- hz0Vqv px0hix
08.066 +r0zJw n-0cc- zr0P-u lw0Ekx -u0g+h n-0fg- M-0VEy yx0dkv Ux0cvz n-0gZ- Rx07dz
08.077 pz0kRv Vv0+Zv P-0cb- ty0gwx xv0Fww -o0jFp q-0fg- wz0Fuz Rz07Fz xv0fVh Fx0xuy
08.088 Fz07dx Vy0Jc- +r0blv b-0Qwx xj0Q-g Vv0lG- -u0wlo B-0ZP- Uz0lMp pz0FMz Vv0tZh
08.099 p+0cg- xv07lk -o0w+g -u0vlo D-0bg- s+0twg px0jqx zv07j+ -o0zho yz0zBv ly0Fhv
08.110 zv0T7z f-0gc- px0+I+ px0-Wl o-0fht h+0vu+ p+0wnz dl0Zwl zw0kdh q-0wK- lv0jB+
08.121 c-0wfz tv0hB+
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
09.000 0c0g21 i00Co0 e80455 i00mQ0 4C0K64 700WH6 0u0Wa5 0u0Wc1 0u0o03 0E04c2 0B0KWA
09.011 c00qK0 J00K91 2C0CWA 8A0mH1 1Y02e5 Z00A43 490A8A 8C0a15 S00gY0 O80YH8 CG0g41
09.022 6G0WH5 a20m38 i00iI0 0E00w4 B00Yf0 160KW9 GH0WeA 8900Z6 WA0AY4 4e0gI0 G60WX6
09.033 K200gA q00a2A B00436 S00gO0 4C0Gg8 Y20CH4 Y10iG2 G304XA a80YWA GA0KW6 5G0mO8
09.044 430WZ4 e80874 Y80gI0 8I0Cm1 0B0mO1 4A0496 C20q24 i00C25 620i28 0D00P6 WC00g5
09.055 0J0qI0 0B0GA6 620mWA X80i21 C20C2A 1A0We6 lr1pFw B-1N7t -B1+po xr1vzu zF1vto
09.066 xs1rFy VR1Jv+ tp1tjg u-1fg- px1Uhh B-1Mvz xr1Bxp -B1gg- ht1vli yx1stu Nz1Vez
09.077 +p1pUv xv1srh J-1siz th1dul i-1g+h pt1bxp -E1du+ yx1TO- -J1+Bh g-1Ew+ -J1P-u
09.088 Fl1Nzu lN1wlg B-17B- tU1Vny Z-1dyv dx1b+v px1Lg- Nz1-W+ sx1Qvx xw1f+h hx1Nzo
09.099 tp1fxv ht1-oo Nt1Flo Rx1-Oy hx1Z+s pt1-0- pz1j+g Z-1gU+ tN1fVv 7-1xny -B1vFh
09.110 vx1Zvz B-1Nzo n-1zju VF1why VF1x3+ S-1bc- b-1cxh M-1P+h -B1lA+ Vj1kZ+ -i1Qlk
09.121 S-1Z-i M-1Qg-
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
10.000 g018e3 KI0gG4 0S1iI0 WI1C34 O41Cm4 K30CI2 KI0K32 3G1m32 3X0GeA qG0gG2 7804u8
10.011 831CJ0 KW2m2A I11i0A b10We6 S802T0 4O1C2A 2G6CI8 GH1iI0 W51OZ0 J80A8A Z40qe0
10.022 0740gA eW1OD0 KW4i84 0E1WeA 4O1i28 8e1im0 C054eA 0S22eA S40e34 aG1eY8 N00g28
10.033 WY1IGA 503q0A 0Q2WeA i0425A q04A4A 870qA0 0K50gA DG0OA2 v00ie0 e90iC0 M20iA0
10.044 aW4C29 170q21 4C1AK4 KH0ei0 0I6o82 4e1oA0 4O12A6 WO1m2A a41qW8 0o1We6 8S0K32
10.055 XW1o06 0q10g6 WO1AB0 8J0Cn0 QG0g0A B10q28 rLFptg +mFFJ+ LFFf-g 3zFUrs i-Cgg-
10.066 p-8rto luEfT+ xU9-Yw -qCNNp zBERFv RuFjC- h-8f-u kTEvlq 3+Fplo ldAEVj nyFflp
10.077 9tFFf+ tnBUa- PjFlSh SzE-go xv9ghz tpCsfl NsBPzw rzAEth rVCxko VBDxjg ckFN+g
10.088 qwFgg- 7-CvI- xU9+op -9E7Tx ikFfg- -d8s7x ENFklu -1F-Iw hlC-gg VLDczh xpApf+
10.099 BVE+pu -T8FLx FyBRnl tRAvlg xfERkw yl9v+o ryDwlu 7VEslg ZvFdkp -T8dUw VR9gvt
10.110 xpAwlg lCFpit -g9flp dyEwtu nVExkg RLFvSx dFEdEx hx9wtg +9FVez ziBlJy byF-gg
10.121 hdEstg tjCFli
\end{Verbatim}
\clearpage\subsection{\stagehead\ 11--15}
\stageinfo
\begin{Verbatim}[fontsize=\tabfont]
11.000 6G04e3 8C0Wr0 O20OC8 KG0AW6 0L0qC0 0D0Gb4 WI00B5 C01i24 0C1i09 8K0KX1 OG0g24
11.011 CG0i44 4W1Ae4 830Aa8 4I0Ai0 e20Af0 Z00m46 GC0mY1 I01KWA OG0g88 4C0I15 e1045A
11.022 mG0GaA C40e38 O20Ye8 W90Km4 0q04K5 0m1iW8 m10im0 e80AW9 GX0YB0 WK08b4 WX0IW9
11.033 OW0o48 8K0eJ0 WI0WX5 KG0A38 WK0Om2 8H0C58 KG0o0A m10G36 0L0mY8 WI0CW5 IW0AW9
11.044 4C0IW3 8H0CZ0 C40gI0 K20C2A GW1u06 W11CW6 AW0Ym1 K10gC0 8K0WU0 WI0Ai0 C01A38
11.055 0D0e64 WI0Km1 KG00g6 e20A1A I20IX4 WH0CG3 Wl0bfA Gx0vu8 um1dL1 3g1pu1 ph3TUv
11.066 Zt3bzp +73scz Fy3wFk K-3rFj Sl3f+h hp3Uhp xf3Jkt tb3bwz ZV3E+r ZV3TSx -L2VEp
11.077 xQ3Zf- uV3g+p Zl3cg- O-3Uhp -L2zhu n-2zgv sl2fh+ xo3Fxg xN2+hg 3-3Vex +q3N7z
11.088 ph3kbx -L2zju i-2Dzh it3+wi Sz3Vmz -A3zBv iV3b-i Zt3g+v uz3UUy -J2+hg yk3Ety
11.099 gl3J-i hN37d+ -n2fvl qV3P+s xB3rwh py3VBy -L2vFp qt3PF+ ul3ZUz xg3vtq u+3fvx
11.110 ot3swh xE3fc- ph3xDy yy3cg- yr3ZVy uz3Fzq xg3cv+ K-3bvl ql3fxk Rz2FTy Rd3sli
11.121 x73cv+ u-2f+p uV3czh Zz3sds
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
12.000 4C0g28 4A0CA1 J00C4A 640AX8 K10YX4 680q09 WC0Wo2 8C0AW9 m80om0 0E0iW8 e80Ae2
12.011 8m0WT0 C40u48 H80O8A B00o0A WA00gA B00Ym2 4C0u44 8C0oW8 8C0C26 450Ye8 2A0uO0
12.022 0b0Go2 C80u84 0u0079 0g0e64 B008e6 0n0Gi2 GC0m49 8900d2 0B0gW8 eG04e5 5G0g28
12.033 0D0IB0 OG0Y26 0E0o0A AG0Ge3 380i28 0D0G95 GC04e6 J00m92 4a0OWA J00a26 2I0Ka4
12.044 B000P5 Y80mW6 2m0u28 B00WeA q00me8 700ge0 0i02E2 380AZ0 4Y0i48 S00GYA 380eWA
12.055 J00We6 890mW9 7000gA X80K16 0S0OWA 680OA2 0o0K2A 3W0AW6 8A0AD0 8A0mG5 -q1gvt
12.066 J-1g+w xk1Ne- yt1gw+ xp1dQz -D1gg- v+1csx -D1wlg d+1Df- Vv1vlg hx1hhw i-1-gg
12.077 J-1wuz hx1g-g tv1RX- -u1fwl xv1Jw+ -n1d+g px1xki -B1tEr w+1Rlo Fx1Zxs +y1te+
12.088 b-1zat yx1Flu ht1fVk hx1xLr lp1+Bv B-1-Wx Z-1cwx +T1FZz q-1lZh px1flw -P1slg
12.099 tv1Ng+ -i1p+i px1f+y R+1vjp lv1dys ls1Bg- pz1Zjl -B1P-o -E1NTk S-1zjg u-1hO-
12.110 zr1Mty Fx1xIz Vp1pFj px1p+g xs1zup B-1gp+ ht1lZp yx1-ii Rz1f+p pt1hRs -M1Pg-
12.121 h+1Ukp xp1wFs tv1tZr VU1gVw
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
13.000 0p00cA ee0IW5 0C30c3 350CB0 8i0Ge5 8n00gA 0r02e6 r00g88 ae0C85 GB0We5 6m0AW6
13.011 S10g22 iW04J4 a900w1 0v00fA y00i28 8b0WX3 0A30g5 a50YE0 S20Ao0 Ca0e25 mX00gA
13.022 O032e6 0v0ga0 9e0C49 OY04A5 Wu00b6 h00C31 4Z0Gf4 SG0o0A 0M20JA i02C2A E01oA0
13.033 4u02aA K30gI0 mX0im0 O30Wo4 am0CWA i10g28 ee0m15 0632eA 8e2gA0 Go0i05 O60WQ2
13.044 S40CGA E10C38 eX0g28 063WOA 883g09 aX0A83 L01OK8 W83Wa6 y00iA0 Ce08X3 a224O9
13.055 W700f6 S20iA0 em0WH6 OK04e5 Gf0WY5 iW0q24 uW0m38 C60GY9 Wg00g3 J10iY0 fz7fR+
13.066 Jl7bwl yR7lcw tx4kxo tR6Flq E+7Zjz lx4rhh t77jzo y-4Zc- Bl7vEz hN7pjh Vt4gtp
13.077 yv7vq+ Jl7cwx -s4+Bj yw7glp hk7Fgl -c5Rkj -y4+wg VF5-uu dy7wyh qx7RMt -F4klu
13.088 Zt7P-i ux7Ppz pd7Ne- -F4zhu Dz77tp Rv7-io pk7bP- -F4+wu kw7Pjl xB7Zxy xg7bRl
13.099 yT7+ku Bz7c-g sF7c+s ph7sPz J-5zBk q+7slg xL7-Aw yp7gpz w-4bwt pv7FM+ xx4rc+
13.110 pU7pux lt4+ho xt4stg Tv7vwy iz7gzs ut7clv yj7dyh xt4FPz pj7Fux yT7Zg- V+4g-o
13.121 tR57-u C-7cg- ql7gg- yw7f-g
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
14.000 m21Y1A EW0gY0 4q0oe0 WH12A6 0y02a6 D80AZ0 q10Cc0 We12Q2 Gm14e6 q40C16 4Q0AW3
14.011 Wm14aA 0T02g2 4q0gA0 KO0i88 0w04aA mK0YX4 1m1Ae4 KW1GS4 0N04w0 Gn02I3 4q0Ae4
14.022 CO0AW3 AO0YW6 h00g0A i10AW6 q10iA0 i102e6 GX1Ya8 1X1Ae8 321mI2 Gg0Yg0 0w02e6
14.033 4P0Ce1 0d04u8 GX1YWA q10GJ4 q20gI0 0u14Y6 Ge1aW6 4f0mK4 0E18J4 0w02Y6 0Z18aA
14.044 4E0Ce2 0R04e5 Wu0Ae1 4L0C92 aO0aO8 0T0YW6 K30A1A q20C16 J40YWA GO12u4 C30gm0
14.055 B10GS2 W512XA Gu02eA 4e1gI0 4S0iY0 WE02c1 m21Y94 qG0g24 KH0ie0 0U02o8 iw0fk4
14.066 ye17B6 qn1fw8 hx3Nks -E3-gg sl3-gi xh3tEj Rz3Ntq -S3-Yk UV3D+k Rx3NX- -R2tho
14.077 -c3-go +j3kxg hl3tki wl3g-o -f3-go c-3-go xV2gw+ jV3g+p -q3-Ap -u3D-g xN3lwu
14.088 c-3gg- lz2VJp P-3ZNz u-3Nxo xx2gwz -n3-gq ly3VW- Rx3thi Vk3fkz -u3Vko pl37Vr
14.099 xw3vzu q-3fwt -o3-gg t+2Vko Rt3tqs zF3hxi -n3-og VT3-Cw Rx3tG- n-3bwl lR3VXt
14.110 tz2Fzo xh3gxj ll2NNh lv3-ap jx3-Ay hl3Nti xt2tho F+3-Yp -R2RRp h+3N+i rz3zBp
14.121 -n3-uq +h3lko xd3Ncl +d3+wo -o3Vjg Z-3-go B-3tLj
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
15.000 i48i48 gW1gW1 YW6YW6 gW1gW1 C1AC1A 46A46A Ym2Ym2 8e58e5 In0In0 gY0gY0 A23A23
15.011 Oe1Oe1 YG6YG6 gI0gI0 OK1OK1 IWAIWA iW1iW1 u06u06 KWAKWA I98I98 0V00V0 A25A25
15.022 qW2qW2 mW3mW3 m13m13 C16C16 mI4mI4 g0Ag0A qW8qW8 A52A52 AE0AE0 uA0uA0 aWAaWA
15.033 o21o21 WM1WM1 Ge6Ge6 CWACWA 4p04p0 g21g21 gF4gF4 VhuVhu p7zp7z UjhUjh -mh-mh
15.044 +Bw+Bw jyhjyh pqlpql xwoxwo bwzbwz +hg+hg JzpJzp wvhwvh RzuRzu -ig-ig tyqtyq
15.055 tqhtqh tputpu QsxQsx NpwNpw NSxNSx LwtLwt wTkwTk -Ah-Ah PtwPtw puzpuz ZwzZwz
15.066 wypwyp -Ih-Ih di+di+ dUhdUh
\end{Verbatim}
\clearpage\subsection{\stagehead\ 16--20}
\stageinfo
\begin{Verbatim}[fontsize=\tabfont]
16.000 440Wc2 180A34 900g88 0C0Ge3 820eWA C00A83 G20e68 Y00GL8 0C0OI8 480Of0 500K62
16.011 W20aK8 8208M1 O00g28 600O64 0C08IA 420WL8 120A38 600O68 060Aa8 4208J4 180qY0
16.022 900e38 030eI8 420WJ8 220qK0 900I64 180O26 W208M4 C00A31 C00GN0 W20uG2 8200t0
16.033 500o28 C00I68 a00YW9 W208M2 840K34 K00u48 W20iW4 420eE0 e00u28 0304AA G202Z8
16.044 410OI1 0C02o2 K00I38 220CI4 0302S8 a00qI0 120e68 X00mK4 0C08M8 G80i22 500g28
16.055 03026A K00OA1 180g22 K00g28 0C04c2 420KK8 K00a64 C00u28 W40qA0 0308M2 H00C58
16.066 e00o28 m00WY3 PC0wM2 +00vp0 3B0Uc2 BC0QV0 h40v36 BC0Lf3 3E0gg9 730-03 KE0fg6
16.077 w20+I8 p20xH2 730gf5 F807R4 760hJ1 DC0gg9 jV0pRy xT0jlg vV0g-o yV0v+o xT0+hu
16.088 pV0jUy yV0DVj xT0jFj rV0cVh NV0vZ+ VT0+Bh TV0+wo xU0B-u lT0xBh TV0c-o RV0Jk+
16.099 VT0+hg vV0pxo vV0cVp lU0+ko -S0fVr sV0rzg zT0TFk VU0c-q yV0P-o xU0slg -S0Z-o
16.110 rV0lpu lU0+Bk -S0f-q FV0jlu VT0thi vV0g-u lT0vBt RV0rxo zT0jxq VT0E-i xT0klo
16.121 jV0k+i tU0p7+ lT0zBs rV0f-u pV0p5- tT0Ulg
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
17.000 LW0C13 K60eO2 GP0Wa3 YX0GKA cG0gm0 n10Y91 GM0WO3 PW0q0A IH0A83 b10K32 4Q08a3
17.011 OX0Y29 6I0293 P402J8 WQ00f3 S01W3A mH0233 L40KH8 6O0YW3 Q01O15 mK0q03 M40oG2
17.022 WP08Y3 f012AA HI0eq0 2918e6 1Q08e3 HX0A2A cG0i09 q10K32 1P04Y3 H11I26 WJ0W35
17.033 S20uG2 SG0o03 K11g0A KH0e13 4f04Y6 4Q02O3 b01g06 6H0A83 550YI2 GE00s1 bW0A1A
17.044 1L0893 L10g22 0R00g3 4g08AA cG0im0 5C0AW3 WM00J3 me0W3A GJ0u03 M40iG4 HO0eW3
17.055 L01A2A AH0e23 L10i21 mO0WX3 SW0I23 iG0u03 550CI2 IO0aW3 uW0g0A QG0u03 S40gG2
17.066 0R00g3 g01i0A 7B1Mg3 t50VA2 t50rY3 t60kQ8 zs3rPx J-3cwx ht3MNx rt3fN+ r+3Pvx
17.077 Vr3+Ox -B3+ho r+3gpt xr3hJx B-3Pwl rt3ZRx -D3zvq r+3gvl Vr3+Ix J-3fwl lr3UJl
17.088 zF3wxg rz3gst ts3BRz -D3zpo J-3fwl Nt3wQx -B3zhq p+3gwx pt3ZRx VF3zwu r+3fwl
17.099 tr3dJl -B3xhg Nz3kol Rt3sQt L-3Pvx -i3xnk xF3vxg L-3gwx Vr3+Il xF3kxo 7-3Jwx
17.110 pt3ZRx r+3frt
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
18.000 h00gA0 P40O15 0g1i28 mH0iA0 0n12u4 5X0WeA c10mI8 mK0Gb1 9W1o06 0s0W56 3C0GIA
18.011 4C12Y3 YK0o24 6810E9 0n1Oi0 iG0KW6 Y60qO0 0R0OW6 8D00+0 8Q0oC0 gG00c6 8f00P9
18.022 Ga1eGA eO0Ya4 0n1aWA c80e46 E10A2A aW1Ao0 710g0A 3Y04w0 mH0IC8 c102v0 WS0aA4
18.033 WL0AL0 Ge1AW6 8S0q03 8m1CWA mY00Q6 0Q1WeA 4J0A85 8H1We3 AH00EA 0g1A8A BG04Q4
18.044 Wa1We6 9A0o44 4a1e26 3O0YO8 0U0AW3 Gu0g0A 4C1m38 0n1278 N00ae1 mO0CZ0 WE0AO8
18.055 4H1eD0 0M1I8A 6e0AC2 M20I68 8Q0AI2 d00I2A 1O1YH8 B20iA0 m30q84 Z10iY0 Om0e25
18.066 710CE0 o40WF0 xk3-go zh3c7- -E3tso tV2tBy Z-3xPk Z-3g+h d+3gwx pl3lQp -R2gUt
18.077 xh3wlo -c3bg- px3f-g Uz3-go p+3xZw -u3Uwh Fx3wg+ dt3Mwx -f3pf+ Vs3tex J-37f-
18.088 L-3pyk B-3hgx t+2hFh Z-3ff- pt3Zwx -j2gZ- p+3crt xd3-Ap pz3gsx th3F+o Vd3lko
18.099 zh3xko J-3bg- i-3f-g +T3v+i -D3Plh -o3duz ly3Fkv xd3plu -N2TFh
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
19.000 700i24 K20WE8 aG0We6 0S00g6 C10WJ1 4m0AJ0 aG0WO6 WY00gA S00iC0 460WOA 4C0C34
19.011 0o00gA i00iA0 K40i21 4m0Wa6 0M00gA C10AE0 2O0We5 4I0AM0 0M00gA C10gC0 4K0WYA
19.022 700Wy0 W500gA C10iC0 a10Wu1 4m0W6A 0M00gA GK0C2A E004e6 a40g09 0M00g6 C40i28
19.033 KW04eA 450WE8 0c00gA C10Wf1 4m0iY0 4C0Wo8 0M00QA C80AI4 KG0iA0 CW0iO0 0M00E6
19.044 S00g05 450C38 KW0We9 0M00Q6 CG0WJ4 4K04E8 KG0WB4 WX00w4 700CE0 B00C31 KW0IA2
19.055 0M00g6 7002Q2 460WIA KW0WeA 0c00QA GY0g09 700WeA 4O0WYA 0M00gA C10Ag0 a20gA0
19.066 4H0WA5 WY00gA -f1g-g tU1gxw -71glk lh1-gg N+1vJ+ -g1g-o ly1Plv Nl1g+w -o1g-q
19.077 th1g+v Vr1fls ld1g-o NV1fE- VF1fVs tr1vps -o1f-o tp1f-o yl1gwx -J1f-g -c1c-u
19.088 N+1vFw Vy1fF+ F+1fxh N+1fc- -71flw N+1ghz yz1Pw+ -S1gVr 7-1gh+ tR1fs+ -Z1ftw
19.099 yl1Q+k VT1gVr N+1fh+ yl1gRl -q1fVj Vy1fRl tv1+Dh -n1Z-g yz1fs+
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
20.000 KW1AK8 i20CD0 CW1e13 aA0AC8 4S04XA 0f1g88 CH0a94 4E0Om8 S10Im2 Wa14C6 y00aD0
20.011 4e1YK8 4E0mY2 0g10Z6 eH0Y38 4Y1YG3 K11eGA 0b12i1 CA0Kn0 aO0AI2 aW1OGA G61im0
20.022 i10K91 4P0Y83 4I1g28 f10gA0 921AB0 4m10D9 WS0GT0 i800EA 0T0m51 4D0ae4 1m1Y1A
20.033 m30GM2 Ge18A9 4Z0Y4A y00CG6 GP0g44 5O0i06 4E0YWA Ke0eC4 Gm1gO0 SW0an0 4A1YG3
20.044 4n0KGA mm0ge0 CK0e51 4i0aW6 4e1W5A mI0i84 8C1C13 aO0YG6 eO0OW6 Cm0iC0 i01O54
20.055 470AGA SW0C83 S10o06 i40C91 C60Y43 4M0mO8 0r02YA 5C0Gu1 4A1KW5 Gq08O9 Ga1WO3
20.066 CW1i42 4X1C89 SQ1vY6 yq0wg8 i-3P-g -Z3wto th3NEl S-3-ug -P3VMy N-2dkj -w2+kg
20.077 tp3p+u Vk3wNv Nx3kwp yl3g-i -o3lko Nt3dwv -L3tko ts3kkv tt2gxp -p2wlo i-3t3z
20.088 td3k+i Vd3vFp +T3d+o S-3gj+ -p2vhp zd37Vv y+3wgt -g3lQs Nz3hwv yl3fxh Vw3hFp
20.099 Nl3dwv dx3rlo zh3bVv i-3-uq -f3csx xN3hUy -P3Uto c-3glw Vd3tko
\end{Verbatim}
\clearpage\subsection{\stagehead\ 21--25}
\stageinfo
\begin{Verbatim}[fontsize=\tabfont]
21.000 Ga04X6 8A00f9 2C0uA0 0D0K31 7004e6 0g0u28 J00i06 WC0YS0 7004eA 0D00t0 Y10A85
21.011 8K0gA0 Q002OA 9G00T2 4A04D1 0D0mC1 340IJ0 eG00x0 K400f6 8A0mC1 WA02Y6 XG02b8
21.022 u004Y6 6G00c3 i00oA0 0M00L5 q00Gf8 GC04Q2 q002P2 L00mW9 X108Y3 0D02u1 0o0GA6
21.033 6W0gC0 450Ge6 u00Gu2 Wm0iY0 0D0em1 a80W66 YG04q1 4m0o06 150q05 A10AG6 G50gW2
21.044 Y80g24 8Y0Y86 0B0iC0 mG00b3 4m0q84 Y402X3 Gm0Ya2 450qm0 A80g0A 1m0Ku0 700CWA
21.055 m104j0 0q0g24 G30IW3 7004eA 0E0g41 W50IW6 m10C16 W50aB0 3G0WL1 450IO2 WC0CG3
21.066 4C0aWA 2a0GA6 ls1ff- xy1xI+ Vp1bE- Z-1jlu tp1VXz xN1cQ- Fx1Rvk -E1wcl xj1Vho
21.077 f-1cwl pz1dkv 7-1Qzp -o1g-o yx1Vik ts1Nnz i-1tpu dt1J+j Vs1Tlu pz1pwv -q1vdh
21.088 hx1b+w Z-1tEv yz1Jlh xp1fw+ q-1-iu Z-1Qw+ tp1gg- VU1cwl dt1wBl zs1Qwx tT1-gg
21.099 -o1c-o yt1-ev -B1ta+ lp1Ek+ N+1+gp -71Dk+ -b1rsp
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
22.000 C40WB2 460C89 J00CZ0 0B00gA 340CC8 430KWA 700g0A 0700g3 C20WXA X80GHA a10o06
22.011 W600g6 150KI4 460mG3 C80gA0 320Ge6 310A45 450CW3 340C34 0B00gA 430Ce1 490Cm2
22.022 i00A16 0700g6 450We3 2502Y9 C20CC4 0B00QA J00WO6 460WA3 380C4A 0B04e5 a10WY6
22.033 E00aB0 J00iA0 0B00g6 460WD2 D00a86 700iI0 0700Q3 450C26 a40AW3 q00A2A 0B00gA
22.044 460g84 430G93 S00CW6 0700gA 450iW2 4A04I5 J00g21 0700gA S00CB0 2902Y6 B00mM0
22.055 0B00f5 C40AC2 4A0Gf1 Z00gC0 WA00gA 340WB4 4A0Go4 Z00CZ0 0700fA 340Ce2 4A0GAA
22.066 490gW4 0700Q6 tz0Q+w -v0f-u tl0frl -p0Z-g V+0f-u N-0QUl t+0whv tz0ZUx -w0gVk
22.077 tt0f+p F-0gdt -w0fNl N-0wZl -v0glw lz0wNy d-0syp Vz0lhu N-0vil N-0Fww tx0wks
22.088 Vt0gtw d-0vix -v0g-i t+0Qk+ -h0Qjx -k0fFt tt0Qkl -p0-qo -v0gF+ t+0gUt -p0gVk
22.099 tl0f+p -h0vFh -v0fF+ tl0vxg Vl0wjv N-0fkx -h0c-u
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
23.000 4C0WM1 D00ID0 4O0IS0 C102E8 a40W72 0P0g09 3102o1 700i21 700A83 700i24 700CE0
23.011 K20AX4 700u84 0E0aZ0 WO0YO1 a10C26 C200N2 4C0g06 7008c1 0E0Aa4 B00Ic0 0Q02C5
23.022 7008S1 4H00Q5 C10qI0 P002S4 C40i06 4O00g6 C108T0 0P00gA CG0OB0 a20Ae1 J00im0
23.033 0B0IW9 K10iC0 S00A26 700CB0 WK00g9 700C34 2I08a3 GH0Wi2 CG04N0 4504P1 4300QA
23.044 K100gA G500g6 700mK1 4H0Wa6 C10o03 700AG9 2H0A2A 490mm4 070oW8 S00i48 S00i41
23.055 Y200gA K40OW3 0M00E3 340i41 2I02S8 0B0W96 WC0iC0 4O04u1 4O0u88 4O0CW3 m10W5A
23.066 S00CW5 e204a6 aU0bQ3 ZL0bEA iQ0cf3 Vx0DFx -v0s+g tt0M+h V+0fVw tx0tDr -v0Fdj
23.077 t+0tyo xx0w+o -v0Utg Vx0+Dh xz0-Ov tx0vvp -w0+ho y-0b+p t+0lMh Vt0Ezs -w0zJh
23.088 t+0Fft t+0ckt lx0+Ep t+0Pwx tx0FUh d-0Zvx t+0-Ck tt0sjh -v0zko t+0J7- -v0clk
23.099 R-0sNh y-0bxy -v0ch+ R-0pFy tx0vFr -y0gM- -y0zDp
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
24.000 C80IQ0 1I0O16 J00AY2 8602e3 1C0o24 q00A61 0Q04e6 WO0Ob0 4C02q8 P00O29 0Q0Ge6
24.011 460Wv0 a20ie0 m40A45 WO0aC1 m10GI3 0Q0g48 8K0Wh0 OG04u2 070IO2 a20A29 q008eA
24.022 460Cu0 8O0CZ0 i00CWA 1A0Ii0 310CM0 4O0874 S00g88 8K0o21 Z000Q6 8C08Y3 S00AWA
24.033 G304c1 O40aP0 0M0GXA a200EA 8C0mY8 0L0KW6 0Q0AX4 a20iC0 1O0Ki0 Z000f5 0700U8
24.044 620YW3 620mL0 Z000Q3 0Q00BA C200g6 Y202p0 WO0qC0 8O02k0 L00eg0 3G0Ie4 J004P1
24.055 X202K6 WO0IW6 X802HA 3G0O94 WH0W5A C20C26 C40OS0 4O0OB0 1A00JA S00g28 1H0K13
24.066 0J0q21 GO0a68 h-0wa- xx0tY+ l+0c+h V+0hdv V+0Mvt l+0-gq x+0flp p-0rzg -w0F+g
24.077 F-0NB+ -w0lyo -w0fwt p-0jlo p-0pxo xx0gxw xx0zhu xx0Rvj -w0P+h x+0UTj N-07s+
24.088 -w0fVh xz0+3l R-07dx tx0Fgz p-0bwt Vx0BQ- -w0Fqz lx0xuh -w0fzp x+0Ucz p-0dUw
24.099 -w0g-g d-0Fux lx0g-g xz0bh+
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
25.000 h00GX3 E80o81 Gq00PA 4q0GOA K60GXA WE00w1 Wq00c6 2o04a9 WD00U1 f10mE0 S40mf0
25.011 j00uA0 B40iY0 Wq00Q6 A50Wy0 4S0Ge5 OC0WXA W700E6 me00D5 B10gC0 B20gA0 Gn00r8
25.022 GQ00P6 HA02u4 q10Gb4 w000w8 mO00h8 2q04e6 KC0g05 Wq00g5 Om0WHA 1S08eA Om0WH6
25.033 GB0aC8 Gq00b6 1f0Ge3 KC0GZ1 HH0G95 Gi00P6 2g02O6 BW0gW1 Wo00U1 EW0mf0 4g02u8
25.044 4o0Ge6 CI0ma2 Gq00bA h00oA0 Cm0mWA Wc0m62 S10mE0 h00gA0 KX0g24 Wo00w1 GB00b6
25.055 n20G71 K50Gj0 WE00k1 9m00JA h00uA0 B80oG1 WJ00s8 Cm0aW6 1S02e9 B80iG1 8q0o06
25.066 i20mJ0 j00aB0 -v1vDl R-1fxp -y1vRh h-1Z+p -r1ptg R-1f+p -s1wlo xt1f-g xt1f-o
25.077 R-1g+h Vt1vzo xx1fVy -w1vxg tt1flh xx1Zxh -r1vFp -v1vFj -r1rlg Vx1krh xx1fVh
25.088 Vt1wzo l+1swh xt1ZFx Vz1vjs -w1vFh R-1czj xt1f-g xt1f-g xz1clp tx1wUh R-1gzk
25.099 -s1wtg R-1gzh -y1wpp xt1f-o
\end{Verbatim}
\clearpage\subsection{\stagehead\ 26--29}
\stageinfo
\begin{Verbatim}[fontsize=\tabfont]
26.000 2n08e6 h00iA0 B40ie0 8q02u8 3m0Ww0 Wq00g3 B10gC0 1M02i2 8700g6 Wq00Q6 h00uA0
26.011 4f0oI0 u10WF0 WL0AK4 B40ie0 1S02e5 8E0Wu1 390m31 B40im0 4q08e9 B40WaA Wo00k4
26.022 D80o21 8q02u1 1D02O6 k00uA0 C90A91 2q0Wa3 J40Af0 Wq00gA OC0Wj0 8E0Wu1 J20W72
26.033 Wq00g3 3a0g06 4D08q8 8f0CO4 WS00g9 J10gA0 870WS1 8q0Wu8 O90Aq0 B10AD0 1c0Wu2
26.044 8D0WK3 HI08P1 IA0496 1q0Gu1 8D02C6 WP00QA Wq00c6 4E02u8 8D0W3A KI0GP4 J10iC0
26.055 4i0Ge6 e60Au0 Wb00cA B80o81 8Q0GeA 1c02O6 h00iA0 SW0g81 2Q04eA 350C1A h00iA0
26.066 Im0GX6 Z202KA Vm0wX9 hL0fM6 Vt1dzu xt1g-g h-1vjp tt1Q-o -r1wlq xt1gVh h-1f+v
26.077 x+1fxp h-1g+p xx1fVp Vt1wlo xt1Q-u h-1Q+v xz1flp -y1vhv xz1glh Vz1wrv Vt1wzo
26.088 xt1gVp d-1wjk xt1fVp -r1vxg V+1wjp xt1g-o h-1fkl xx1gVv -s1Uxq h-1g+h xt1f-o
26.099 -r1wli xt1flp h-1f+h xt1fVh
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
27.000 e100Q6 6G0A1A Z008O5 580q44 J00GK6 0M0GT0 G30Wb4 0M02I9 8O0qA0 910GS8 8O0CW9
27.011 GO0Wg1 0P0AE0 WO0OJ0 070iY0 0Q0aI4 O40Y26 u00g44 4H0G56 6102g8 3G02n8 4O0AC8
27.022 380O34 W50C91 320CB0 0E0I2A C40e8A 540G9A 340eC4 I10O26 340Am1 310C26 3G04P4
27.033 WO0ab0 C80Wg2 m40A1A 920m26 0Q0A16 0P0g06 f00aI4 8O0Y86 230Wi8 c00We9 0P0q06
27.044 J002a6 X20CH1 8O0u05 m204Y5 0Q0KWA 310WeA C10A29 AG0Wu4 q002YA X20A26 X40AW6
27.055 320Wb4 6G0CI2 C80aW5 0P0ag0 910OI8 0Q0iG4 GK0G78 0Q0WX9 1C0mJ0 G30WO5 G902E8
27.066 320A54 Z000U2 xx0fwx l+0k7l -w0sX- xx0vFy xx0lDp Vx0gRl N-0+Yl xx0vdr h-0toh
27.077 -w0g+p p-0L-o lx0wPz x+0Vaz -w0gth xx0-gg Vz0f+h -y0jyp l+0Fhy F-0cJ- Vx0Jw+
27.088 p-0hcl -w0tJj p-0da- xx0TPz -w0DU+ p-0v+g R-0hdy V+0vut tx0+hg tx0D7- -w0+Lh
27.099 h-0b-o p-0gM-
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
28.000 C40A64 M00Ga3 700iC0 0M00g9 C20CX8 2O0GA6 4I0AW5 0B00gA K40CP0 B00WQ1 4C0Am4
28.011 0E00gA 4C0Cm2 E00Wu1 C80g21 0J00g6 4O0Cg0 700Wg8 B00W72 0L00g3 4O0Gq4 1O0IB0
28.022 i00C64 0P00Q5 C104O6 700m38 460We9 W308O6 C20AY2 D00CB0 J00AJ0 0P00g3 Z00i28
28.033 2I0WY5 380WY3 0Q00g5 4H0gW1 4A0Go8 4O0CG6 0E00g5 a20Co0 4K0WI3 i00Ae2 0Q00g9
28.044 K40CC1 4O0gA0 B00A58 0E00g6 450CQ0 4C08S1 CG0OI1 0M00Q6 S00WR0 460WQ1 B00gC0
28.055 0L08B1 C40Ae1 4O0WI5 450WY9 0L00gA K40AI1 I10Gu1 380AK2 1K00d2 4O0AO2 430WY6
28.066 340WR0 9800g6 F-0gxh Vx0d+i tx0gxr N-0thg -w0gjz N-0gsx V+0gth l+0gwl V+0f+p
28.077 N-0wFy Vx0flj tx0gVp lx0gVj N-0vlu V+0fth -w0vBl tx0g-o -y0gh+ V+0wux tx0g+h
28.088 Vx0wEl t+0f+h tx0fhl d-0vpk tx0gVk lx0vUv -w0gxr tx0pgx d-0vFv Vx0gxp N-0vJz
28.099 V+0g-i -w0wFj
\end{Verbatim}
\begin{Verbatim}[fontsize=\tabfont]
29.000 L400h4 740iA0 8q0Wf2 0s0K58 0s0Oe4 Q10AQ0 B800w2 IH0q24 8o0iW4 7104K6 WB00cA
29.011 Ym00R8 4q0O54 710CB0 8u00BA CH0m19 e602E4 Q10I16 0F0Wy0 5m0W78 9602X6 Q20g0A
29.022 8q08Q1 y00u24 3m0aWA BW0CB0 1u04e6 0T0Ca8 0s02K6 P40CE0 Wn0496 0k0a98 a50YH4
29.033 J10iA0 eC0GC3 0v0mW9 Wq0W96 710oI0 1D0a34 0r00b5 O30Ce4 P40C2A 8q0Ki0 0v04X5
29.044 Gq0i44 Q10oA0 1u04e6 0F0AO4 Wo02B1 Q10oI0 0w00g6 p002q4 em0CW6 7W0oA0 KC0e13
29.055 d00C68 W70WB4 1E0a86 Im0a16 0w0m94 2q0K16 gW0239 T004C6 Wu00MA T00YB0 EW0YH1
29.066 1u0eC4 590K34 LT0fg6 Fi0sb1 pD0-81 -v1zyo -r1hFy lz1+hu +t1Dvz p-1xhg xt1r9-
29.077 F-1ghz xt1loy p-1rgl zt1fg- h-1sol xt1fg- h-1l5z zt1MB- zt1rxg lx1bE- Vz1z5t
29.088 xt1Qg- +z1wFp +z1xho ++1vSx -r1Mg- Vz1kBz lz1Qg- lz1j7z -p1M+h zz1zQp xt1cf-
29.099 zt1VQp xz1Pg-
\end{Verbatim}


\begin{thebibliography}{9}
\bibitem{BF}
T.~C. Brown and A.~R. Freedman,
\emph{Arithmetic progressions in lacunary sets},
Rocky Mountain J. Math. \textbf{17} (1987), no.~3, 587--596.
\href{https://doi.org/10.1216/RMJ-1987-17-3-587}{doi:10.1216/RMJ-1987-17-3-587}.

\bibitem{FB}
A.~R. Freedman and T.~C. Brown,
\emph{Sequences on sets of four numbers},
Integers \textbf{16} (2016), \href{https://math.colgate.edu/~integers/q33/q33.pdf}{Paper No.~A33}, 10~pp.
\href{https://doi.org/10.5281/zenodo.10606244}{Archive DOI: 10.5281/zenodo.10606244}.

\bibitem{GS}
D.~Gabri\'c and J.~Shallit,
\emph{An additive-square-free word on five integers},
\href{https://arxiv.org/abs/2611.24441v2}{arXiv:2611.24441v2}
[math.CO], 2 December 2026.

\bibitem{Ke}
V.~Ker\"anen,
\emph{Abelian squares are avoidable on 4 letters},
in \emph{Automata, Languages and Programming} (ICALP 1992),
W.~Kuich (ed.), Lecture Notes in Comput. Sci., vol.~623,
Springer, Berlin, 1992, pp.~41--52.
\href{https://doi.org/10.1007/3-540-55719-9_62}{doi:10.1007/3-540-55719-9\_62}.

\bibitem{Ktab}
V.~Ker\"anen,
\emph{a2f endomorphisms and substitutions},
online catalogue, 2007, updated 14 August 2026, accessed 13 December 2026.
\href{https://www.algebra.fi/keranen/research/a2fsubstitutions/web/a2fEndomorphismsOver4Letters_Lengths102-115_200inNumber_WithParikhVectors.txt}{Table of 200 images with Parikh vectors}, entry 144
(fourth image of length~114).

\bibitem{RR}
M.~Rao and M.~Rosenfeld,
\emph{Avoiding two consecutive blocks of same size and same sum over
$\mathbb{Z}^2$}, SIAM J. Discrete Math. \textbf{32} (2018), no.~4,
2381--2397. \href{https://doi.org/10.1137/17M1149377}{doi:10.1137/17M1149377}.
The morphism $h_6$ appears in
\href{https://arxiv.org/abs/1511.05875v2}{arXiv:1511.05875v2}, \S5.1, p.~14.

\bibitem{Sh}
J.~Shallit,
\emph{An additive-square-free word over an alphabet of size 6},
\href{https://arxiv.org/abs/2611.24441v1}{arXiv:2611.24441v1}
[math.CO], 18 November 2026.

\bibitem{Zh}
E.~Zhang,
\emph{The additive-square-free spectrum below 139 for four-element alphabets},
\href{https://arxiv.org/abs/2610.02215v2}{arXiv:2610.02215v2}
[math.CO], 2 December 2026.
\end{thebibliography}
\end{document}